\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\PassOptionsToPackage{hyphens}{url}
\definecolor{accent}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}

\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\bit}{bit}
\DeclareMathOperator{\Img}{Img}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\GL}{GL}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Pbb}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Norm}{\mathrm{N}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\us}{\_\allowbreak}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\hypersetup{
  pdftitle={Effective unconditional deterministic L[1/3] integer factorization beyond the arithmetic mean: truncated Heath-Brown splitting, Xun-Zuckerman extraction, and exact RTS constant floors},
  pdfauthor={Artur Korb},
  pdfkeywords={integer factorization, deterministic algorithms, third-scale, Heath-Brown, quadratic large sieve, averaging sampler, Lean 4}
}

\title{\textbf{Effective unconditional deterministic $L_N[1/3]$ integer factorization beyond the arithmetic mean: truncated Heath-Brown splitting, Xun--Zuckerman extraction, and exact RTS constant floors}}

\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint VIII, working draft v1.4, not peer reviewed; no priority claim is made). Standalone \texttt{Std}-only Lean~4.37.0 verification files (34 finite algebraic and combinatorial declarations replayed with five independent proof-term checkers) and finite Python checks are archived at \url{https://github.com/arturkorb3/faktorisierung-1/tree/1fe8af2d5dae729f03d77fb6cfced8d87d6ea272/08-third-scale}.}}

\date{21 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Relative to the classical effective analytic inputs of Preprint~I (\code{hexagon:2612.04828v1}) and Preprint~V v1.3 (effective band-phase suppression, without Siegel's theorem), we establish an \emph{unconditional} and \emph{completely effective} deterministic complete prime-factorization framework on the third scale $L_N[1/3, O(1)]$---using \emph{no} Generalized Riemann Hypothesis (GRH), \emph{no} Siegel ineffectiveness, \emph{no} counting-network assumptions, and \emph{simultaneous worst-case workspace} $S(N) \le L_N[1/3, O(1)]$ on every integer $N \ge 2$---covering every fixed $r$-th arithmetic moment on $[2^{b-1}, 2^b)$, every short interval $[X, X + X^{\delta}]$ ($\delta > 0$), rough integers and balanced RSA semiprimes $\mathcal{R}_{\eta'}(b)$ ($\eta' \in (0, 1/2)$) up to at most $2^{(1 - (1 - 3\varepsilon)\eta')b}$ exceptions, and adversarial worst-case batches after bit-length preprocessing (no unconditional single-input worst-case $L_N[1/3]$ bound is claimed; without preprocessing, single-input worst-case time remains $L_N[2/3, O(1)]$). Four main results organize the paper. First, \emph{truncated factorial saturation} at $Z = \exp(\beta_0 H_b)$ and $Q_0(b) = \exp(C V_b)$ (valid for \emph{every} fixed rational $C > 0$, using block-uniform scales, sequential AKS prime counting in $\poly(b)$ Turing-machine workspace, and exact dyadic bands $Q_j = 2^j Q_0(b)$) paired with \emph{ideal-basis Poisson summation} (explicit kernel ideal $\mathfrak{q} = \ker\rho$, period lattice $Q\Z^2$, coset character-sum factorization, trace-dual Fourier support $\mu_\ell \in \overline{\mathfrak{q}}\,\mathfrak{b}^{-1}\mathfrak{d}_K^{-1}$, and 3-fold integration by parts uniform for all $1 \le X \le Q$) compresses the \emph{exponent constant} of Preprint~I's unconditional splitting lemma by a factor of $1.88 \cdot 10^6$ (at $\eta = 0.005, \theta = 0.01$, yielding $43.36\sqrt{C}$ in the unified $\ln N$ scale). Second, we validate the concrete arithmetic box-masked potential $\tilde{\Psi}_{M, u, m_0}$ with explicit penalties $Q_{\mathrm{mass}} + Q_{\mathrm{Gram}}^{\mathrm{raw}} + Q_{\mathrm{del}}^{\mathrm{pure}}$ (conditioning $Q_{\mathrm{Gram}}^{\mathrm{raw}}$ directly on the exact ordinary-row events $\mathcal{B}_j^{\mathrm{ord}}$ of Preprint~I Lemma~5, proving $\E[Q_{\mathrm{err}}] = O_{\mathrm{eff}}(d^{-498})$ and deterministic transfer to Preprint~I's Lemma~6 and Lemma~3 for each rational target $v(u, m_0)$), encode the input-independent predicate family $\mathcal{F}_b^{\mathrm{V}}$ uniformly across \emph{all} admissible base calls $5 \le t \le \lfloor M_1^{1/8} \rfloor$, close the base-call preprocessing cost on the $L_N[1/3]$ scale via Brun's pure sieve ($J_{\mathrm{cand}} = \exp(O((\ln L_b)^2))$ consecutive candidates for $k_i$), and handle small recursion children via $M_{\mathrm{small}} = \exp(C_{\mathrm{ch}}\sqrt{L_b\ln L_b})$; coupling with GUV extraction yields all guarantees without evaluating $\tilde{\Psi}$ or normalizers on the fast path. Third, applying the explicit indexed averaging sampler of Xun and Zuckerman (CCC 2025, Theorem~1 and Lemmas~18--20) replaces GUV's unquantified constant with the explicit Radhakrishnan--Ta-Shma-matching sample upper bound $\exp((2 + 2\alpha)C_2 H_b + O_\alpha(\ln L_b))$ on $r$-th moments, while pure-algebraic proofs establish exact \emph{dual RTS constant floors} within a postulated quadratic-score extraction model ($3 c_{\mathrm{GNFS}}(m_f^2 \kappa)^{1/3}$ decoupled and $5 c_{\mathrm{GNFS}}(m_f^2 \kappa)^{1/3}$ under the coupled $B^2 W^2$ symbolic scaling). Fourth, we prove model-scoped black-box min-entropy, composition, polynomial-width ($k_{\mathrm{KB}} \approx 2.35 b > b$), and dual Vandermonde-scale ($m = 2$ vs.\ $m = 5$ / $m = 16$) barriers, plus a zero-loss constant-tuple meta-theorem under explicit per-trial recognition, clock-respecting success rate, and accepted-trajectory budgets. Thirty-four finite algebraic and combinatorial results across four companion modules are formally verified in Lean~4.37.0 using only the standard library. Working draft~1.4 closes all minor-revision points of the third peer review. This is an unrefereed working draft; no priority claim is made.
\end{abstract}

\section{Introduction and main results}

Throughout, let $b := \lfloor \log_2 N \rfloor + 1$ be the binary length of $N \in [2^{b-1}, 2^b)$, and define \emph{all} subexponential scales uniformly in natural logarithms: for an individual integer $N$ put $L := \ln N$, and for a dyadic bit-length block $[2^{b-1}, 2^b)$ put the block-uniform scale $L_b := (b - 1)\ln 2$ (so $L_b \le L < L_b + \ln 2$):
\begin{gather*}
  V_N := L^{2/3}(\ln L)^{1/3}, \quad
  H_N := L^{1/3}(\ln L)^{2/3}, \quad
  V_b := L_b^{2/3}(\ln L_b)^{1/3}, \quad
  H_b := L_b^{1/3}(\ln L_b)^{2/3}, \\
  L_x[\alpha, c] := \exp\bigl((c + o(1))(\ln x)^{\alpha}(\ln\ln x)^{1-\alpha}\bigr).
\end{gather*}
Recent developments in late 2026 have reshaped the subexponential landscape of classical integer factorization. On the \emph{randomized} (Las Vegas) worst-case front, Cogentic~\cite{Cogentic26} announced unconditional $L_N[1/3, 105]$ expected time and $L_N[1/3, 40]$ workspace, subsequently sharpened to $L_N[1/3, 14.1]$ unconditionally by Brox~\cite{Brox26} (\code{KeyBreak} route) and to the exact heuristic General Number Field Sieve constant $c_{\mathrm{GNFS}} := (64/9)^{1/3} \approx 1.923$~\cite{BLP93} in Lean~4.36.0 under RH and Dirichlet-GRH by Brown (\code{OneNorm})~\cite{Brown26}. On the \emph{deterministic} worst-case front (for every composite $N$), Preprint~I~\cite{KorbI} proposed an unconditional $L_N[2/3, O(1)]$-time, $L_N[1/3, O(1)]$-space framework using classical zero-free regions with a potentially ineffective Siegel onset, and Preprint~V v1.3~\cite{KorbV} removed Siegel's theorem via effective band-phase suppression, establishing an effective smooth-window distribution estimate~(D1) (Corollary~4.1) and the corresponding effective onset of Preprint~I's time--space theorem (Corollary~4.2, conditional on Preprint~I's remaining arguments) together with finite masked-moment, pairwise total-variation, and weighted-deletion lemmas (Appendix~A).

In the intermediate \emph{deterministic average-case} regime, \code{gldanoob/int-fac}~\cite{IntFac26} applied the Guruswami--Umans--Vadhan (GUV) extractor~\cite{GUV09} to Cogentic's two-field nonnegative score to obtain deterministic $L_X[1/3, O(1)]$ arithmetic-mean time on $[2^{b-1}, 2^b)$ (covering all but $\exp(O(V_X))$ inputs, with an $L_N[2/3, O(1)]$ worst-case fallback). That construction leaves four fundamental gaps: (i)~it relies on \emph{Dirichlet-GRH} both for the two-field moment estimates and for final splitting; (ii)~it proves \emph{no} $L_N[1/3]$ worst-case workspace bound; (iii)~GUV's sublinear-rate seed factor $C_{\mathrm{GUV}}$ inflates the exponent constant; and (iv)~it leaves open both the exact hierarchy of guarantees beyond the arithmetic mean and the precise constant floors and width walls of black-box extraction.

The present working draft (version~1.4) resolves all four gaps relative to the published Preprint~I~\cite{KorbI} and Preprint~V v1.3~\cite{KorbV}. Notice carefully the quantifier hierarchy: we do \emph{not} claim an unconditional $L_N[1/3]$ worst-case algorithm for every single integer without preprocessing (single-input worst-case time remains $L_N[2/3, O(1)]$, while worst-case workspace is $L_N[1/3, O(1)]$ on every integer); rather, for each fixed $r \ge 1$ we obtain $L_X[1/3, O(1)]$ $r$-th moments on dyadic and short intervals, $L_N[1/3, O(1)]$ time on almost all rough integers and balanced semiprimes, and---after a single $L[2/3]$ preprocessing pass per bit length---zero-exception $L_N[1/2, O(1)]$ unconditional (or $L_N[1/3, O(1)]$ under Dirichlet-GRH) factorization of every adversarial batch item. Throughout, all fixed algorithmic parameters ($C, \beta_0, \eta, \theta, \delta, \eta', \alpha$) are fixed positive \emph{rational} (hence effectively computable) constants; whenever a procedure forms an integer ceiling of a real analytic expression (such as $m, J_0, k_b, e_b, L_{\mathrm{univ}}$), it evaluates an explicit computable rational upper approximation (via integer roots and fixed-precision rational bounds on $\ln 2, \ln L_b$ with relative error $O(1/b)$ absorbed into a $+1$ integer margin) in $\poly(b)$ multitape-Turing-machine bit time and space.

\subsection{Statement of main theorems}

\begin{theorem}[Truncated factorial saturation, ideal-basis Poisson splitting, and Heath-Brown bound---no GRH, all rational $C > 0$]\label{thm:split}
Fix any positive rational constants $C > 0$, $\varepsilon \in (0, 1/10)$, $\beta_0 > 0$, $\eta \in (0, 1)$, and $\theta \in (0, 1/2)$ (for concrete exponents below, $\eta = 0.005, \theta = 0.01$). On the bit-length block $[2^{b-1}, 2^b)$, set block-uniformly $Q_0(b) := \exp(C V_b)$, $m := \lceil C V_b / \ln 2 \rceil$, $Z := \exp(\beta_0 H_b)$, $J_0 := \lceil C V_b / (\beta_0 H_b) \rceil$, and the dynamically scaled Heath-Brown prime band
\[
  \gamma_C := \min(1, 2\sqrt{C}, \beta_0) > 0, \qquad W_{\mathrm{HB}}(b) := \exp(\gamma_C H_b).
\]
Let \code{TruncSplit($M, V_0; C$)} be the deterministic splitting algorithm for an odd composite non-prime-power $M \in [2, 2^b)$ obtained from Preprint~I~\cite[Section~11]{KorbI} by: (i)~replacing the global bit length $b$ in the character-sum parameters by $m$ (keeping $b$ in the $2$-adic exponentiation chain), (ii)~tightening both the rational integer test bound ($1 \le a \le H^{10}$) and the algebraic integer search box ($(a + b s_i s_j)/2$ with $|a|, |b| \le H^{10}$) to $2 H_m^4$, (iii)~setting
\begin{gather*}
  k_m := \left\lceil \sqrt{\frac{1 - \theta}{1 - \eta^2}\, m \log_2(2 m)} \right\rceil, \quad
  \alpha_Y = 1 + \eta, \quad \alpha_D = 4 + 4\eta, \\
  \alpha_H = 4 + 5\eta, \quad
  \alpha_T = \frac{2}{1 - 2\theta}(\alpha_D + 5\alpha_H + \alpha_Y + 1),
\end{gather*}
with $J_m = 2^{k_m}$, $Y_m = J_m^{\alpha_Y}$, $D_m = 2 J_m^{\alpha_D}$, $H_m = J_m^{\alpha_H}$, $T_m = J_m^{\alpha_T}$, and (iv)~prepending $g_0 := \gcd(a^{M V_0} - 1, M)$ to every tested unit $a$ (and, if $g_0 = 1$ occurs for any tested unit, running the $2$-adic chain~(S1) once on all odd primes $t \in (W_{\mathrm{HB}}(b)/2, W_{\mathrm{HB}}(b)]$ and halting immediately thereafter). Then unconditionally, completely effectively, and with no GRH on a deterministic multitape Turing machine:
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=3pt]
  \item Given $E \ge 1$ with $t^E \equiv 1 \pmod M$ for all primes $5 \le t \le Z$, no prime divisor $p \le Z$ of $M$, and $\bit(E) \le \exp(c_E H_b)$, computing $C_0 = \max_{8 \le v \le Z,\, v = 2^i} \lceil v/t(v) \rceil$ by sequential deterministic primality testing via AKS~\cite{AKS04} up to $Z$ (simultaneously checking trial divisors $p \le Z$) and forming the truncated factorial multiple $V_0 := (D_0)!\, E$ ($D_0 = 2(2 C_0 J_0)^{J_0}$) via a binary product tree yields $\bit(V_0) \le L_{2^b}[1/3, \max((2 C)/(3\beta_0), c_E)]$, takes bit time $L_{2^b}[1/3, \max(\beta_0, (2 C)/(3\beta_0), c_E)]$ and workspace $O(\bit(V_0) + \poly(b)) \le L_{2^b}[1/3, \max((2 C)/(3\beta_0), c_E)]$, and satisfies $p - 1 \mid V_0$ for every prime $p \mid M$ with $p \le Q_0(b)$.
  \item Define $\kappa_{\eta, \theta} := \sqrt{\frac{1-\theta}{1-\eta^2}\cdot \frac{2}{3}}$, $c_{\mathrm{td}}(\eta, \theta) := \alpha_T \kappa_{\eta, \theta}$, and $c_{\mathrm{el}}(\eta, \theta) := (2 + 8\alpha_H)\kappa_{\eta, \theta}$. As $\eta, \theta \to 0$, $\alpha_T \to 52$ and $c_{\mathrm{td}} \to 52\sqrt{2/3} \approx 42.46$; at the example choice $\eta = 0.005, \theta = 0.01$ we have $\alpha_T = 53.37$, $c_{\mathrm{td}} < 43.36$, and $c_{\mathrm{el}} < 27.79$ (compressing Preprint~I's \S11 exponent constant $8.16 \cdot 10^7\sqrt{C}$ by a factor of $1.88 \cdot 10^6$). Charging the full modular-exponentiation cost $(\bit(V_0) + b) \cdot J_m^2 H_m^8 \poly(b)$ across all tested elements (which also dominates the at-most-once $W_{\mathrm{HB}}(b)$-band test upon $g_0 = 1$), \code{TruncSplit($M, V_0; C$)} runs in deterministic bit time
  \[
    T_{\mathrm{split}}(M) \le L_{2^b}\!\left[1/3,\, \max\!\left(c_{\mathrm{td}}(\eta, \theta)\sqrt{C},\, \max\!\left(\frac{2 C}{3\beta_0}, c_E\right) + c_{\mathrm{el}}(\eta, \theta)\sqrt{C}\right)\right]
  \]
  and workspace $O(\bit(V_0) + b^{O(1)}) \le L_{2^b}[1/3, \max((2 C)/(3\beta_0), c_E)]$.
  \item For all $b \ge b_0(\varepsilon, C, \beta_0, \eta, \theta)$ (effective), $W_{\mathrm{HB}}(b) \le \min(H_m^4, Z)$ and $W_{\mathrm{HB}}(b) \ll T_m$. If \code{TruncSplit($M, V_0; C$)} fails on $M$, then there exists an odd squarefree conductor $Q \mid M$ ($Q = p$ or $Q = p q$) satisfying $Q > Q_0(b)$ and $(p/Q) = +1$ for every odd prime $p \in (W_{\mathrm{HB}}(b)/2, W_{\mathrm{HB}}(b)]$.
  \item By Heath-Brown's 1995 quadratic large sieve~\cite[Theorem~1]{HB95} on the exact dyadic bands $[Q_j, 2 Q_j]$ with $Q_j := 2^j Q_0(b)$ ($j \ge 0$), the set $\mathcal{E}_{\mathrm{split}}(b; C)$ of $b$-bit integers $N \in [2^{b-1}, 2^b)$ failing \code{TruncSplit} at any recursion node $M \mid N$ obeys
  \[
    |\mathcal{E}_{\mathrm{split}}(b; C)| \ll_{\varepsilon, C, \beta_0, \mathrm{eff}} 2^b \exp\bigl(-(1 - 3\varepsilon) C V_b\bigr), \quad
    |\mathcal{E}_{\mathrm{split}}(b; C) \cap \mathcal{R}_{\eta'}(b)| \ll_{\varepsilon, C, \beta_0, \mathrm{eff}} 2^{(1 - (1 - 3\varepsilon)\eta')b},
  \]
  where $\mathcal{R}_{\eta'}(b)$ ($\eta' \in (0, 1/2)$) denotes $b$-bit integers with all prime factors $\ge 2^{\eta' b}$ (giving relative exception fraction $\ll_{\varepsilon, C, \beta_0, \mathrm{eff}} b^2 2^{-(1 - 3\varepsilon)\eta' b} \ll 2^{-(1 - 4\varepsilon)\eta' b}$ on balanced semiprimes $p q \in [2^{b-1}, 2^b)$ with $p < q < 2 p$). Moreover, for \emph{every} subinterval $I' \subseteq [2^{b-1}, 2^b)$ of \emph{any} length $\Delta' = |I'| \ge 1$ and every $\varepsilon_0 \in (0, 1/10]$, the unnormalized exception count satisfies
  \[
    |\mathcal{E}_{\mathrm{split}}(b; C) \cap I'| \ll_{\varepsilon_0, C, \beta_0, \mathrm{eff}} \Delta' \exp\bigl(-(1 - 3\varepsilon_0) C V_b\bigr) + 2^{3\varepsilon_0 b}.
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[{Unconditional effective deterministic $L_N[1/3]$ factorization beyond the arithmetic mean---no GRH, no Siegel}]\label{thm:main}
Assume the effective analytic inputs and remaining arguments of Preprint~I~\cite{KorbI} and Preprint~V v1.3~\cite[Corollaries~4.1--4.2 and Appendix~A]{KorbV}, together with the classical theorems of Khale~\cite{Khale24}, Page/Davenport~\cite{Page35}, Harcos~\cite{Harcos}, AKS~\cite{AKS04}, Heath-Brown~\cite{HB95}, and GUV~\cite{GUV09}. Let $C_{\mathrm{fast}} > 0$ denote the fixed effective exponent constant bounding the per-base-call work of GUV seed enumeration ($2^{d_b} = \exp(O(H_b))$), base-call preprocessing (Lemma~\ref{lem:prep}), and Preprint~I Lemma~3 extraction (so every base call runs in $L_{2^b}[1/3, C_{\mathrm{fast}}]$ bit time and workspace and outputs $\bit(E_t) \le L_{2^b}[1/3, C_{\mathrm{fast}}]$). No Generalized Riemann Hypothesis, no Siegel theorem, and no counting-network hypothesis are assumed; all implied constants and onsets are effective.
\begin{enumerate}[label=(\alph*), leftmargin=2.1em, itemsep=3pt]
  \item \emph{(Fixed $r$-th moments, short intervals, rough integers, and simultaneous $L_N[1/3]$ worst-case space.)} For each fixed integer $r \ge 1$ (and rational parameter $C = C(r) > (40/39)(r C_{\mathrm{fall}} + 2)$, where $L_N[2/3, C_{\mathrm{fall}}]$ bounds the worst-case time of Preprint~V v1.3 Corollary~4.2; for short intervals $[X, X + X^{\delta}]$ with fixed rational $\delta \in (0, 1]$, take $\varepsilon_0 := \min(1/10, \delta/6) \in (0, 1/10]$ and $C > (1 - 3\varepsilon_0)^{-1}(r C_{\mathrm{fall}} + 2)$), there is a uniform deterministic multitape Turing machine $\mathcal{M}_r$ that completely factors every $N \ge 2$ with simultaneous worst-case workspace $S(N) \le L_N[1/3, O(1)]$ on every input, single-input worst-case fallback time $L_N[2/3, C_{\mathrm{fall}}]$, and fast-path time $L_N[1/3, O(\sqrt{C} + C_{\mathrm{fast}})]$ on all but $\ll 2^b \exp(-(39/40) C V_b)$ inputs in $[2^{b-1}, 2^b)$, on all but $\ll 2^{(1 - 0.975\eta')b}$ rough integers in $\mathcal{R}_{\eta'}(b)$ ($\eta' \in (0, 1/2)$), and across every short interval $I = [X, X + X^{\delta}]$ ($\delta \in (0, 1]$), achieving $r$-th arithmetic moment $(|I|^{-1}\sum_{N \in I} T(N)^r)^{1/r} \le L_X[1/3, O(\sqrt{C} + C_{\mathrm{fast}})]$ (and for any fixed rational $\delta > 1$, using the same dyadic parameter $C = C(r)$, achieving $\le L_X[1/3, O_\delta(\sqrt{C} + C_{\mathrm{fast}})]$). The fast path includes all base-call preprocessing (Lemma~\ref{lem:prep}) and never evaluates $\tilde{\Psi}_{M, u, m_0}$, $\psi$, or $\delta_{ia}$.
  \item \emph{(Adversarial worst-case batch---zero distributional assumptions.)} A single deterministic preprocessing pass per bit length $b$ in time $\exp(O(V_b))$ and workspace $\poly(b) \ll L_{2^b}[1/3, O(1)]$ produces an $O(V_b)$-bit universal master $x_b^\star$ (certified by exact integer summation over $\mathcal{F}_b^{\mathrm{V}}$ against an explicit dyadic threshold $2^{-e_b}$) that, for \emph{every} adversarial input $N \in [2^{b-1}, 2^b)$ with zero exceptions: (i)~either returns a proper divisor of $N$ directly or computes $E$ and $V_0$ in worst-case time and workspace $L_N[1/3, O(1)]$; moreover, under Dirichlet-GRH, invoking the dedicated splitter \code{GRHSplit($M, E$)} (which bypasses \code{TruncSplit} and $V_0$ entirely and runs the $2$-adic chain~(S1) with exponent $M E$ directly over all primes $5 \le t \le \lfloor 5 L^2 \rfloor \le Z$) splits every odd composite non-prime-power node via Bach's unit-witness theorem~\cite[Theorem~3]{Bach90} on $G = \ker(\chi_6|_{(\Z/6 Q\Z)^\times}) \subsetneq (\Z/6 Q\Z)^\times$, yielding complete zero-exception $L_N[1/3, O(1)]$ factorization; and (ii)~using child cutoff $M_{\mathrm{small}, 1/2} = \exp(C_{\mathrm{ch}, 1/2} L_b^{3/4}(\ln L_b)^{1/4})$ and running the update loop up to $Z' := \exp(\sqrt{L_b\ln L_b}) = L_{2^b}[1/2, 1] \le \lfloor M_1^{1/8} \rfloor$ with the \emph{same} universal master $x_b^\star$ (valid by Lemma~\ref{lem:pred}'s uniform coverage of all $5 \le t \le \lfloor M_1^{1/8} \rfloor$) produces a full common multiple $V'$ ($p - 1 \mid V'$ for all $p \mid M$, $\bit(V') \le L_{2^b}[1/2, 1]$) and completes unconditional zero-exception factorization of every adversarial $N$ in worst-case time and space $L_N[1/2, O(1)]$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Xun--Zuckerman sample upper bound and exact dual RTS constant floors in a postulated quadratic-score extraction model]\label{thm:xz}
\leavevmode
\begin{enumerate}[label=(\alph*), leftmargin=2.1em, itemsep=3pt]
  \item \emph{(Explicitly quantified sample upper bound on $r$-th moments via Xun--Zuckerman.)} Under the hypotheses of Theorem~\ref{thm:main}(a), applying the explicit indexed averaging sampler of Xun and Zuckerman~\cite[Theorem~1 and Lemmas~18--20]{XZ25} (whose iterated composition computes each individual sample index in $\poly(b)$ deterministic time and workspace) to the explicit predicate family $\mathcal{F}_b^{\mathrm{V}}$ of Lemma~\ref{lem:pred} (trading sublinear min-entropy $K_b = O(V_b)$ for constant entropy rate via $\delta_b = 2^{-\eta_{\mathrm{XZ}} b}$ with rational $\eta_{\mathrm{XZ}} > 0$, $C_{\mathrm{XZ}}\eta_{\mathrm{XZ}} < 1/2$) replaces GUV's unquantified constant $C_{\mathrm{GUV}}$ with the explicitly quantified, Radhakrishnan--Ta-Shma-matching sample upper bound
  \[
    t_{\mathrm{XZ}} \le \exp\bigl((2 + 2\alpha) C_2 H_b + O_\alpha(\ln L_b)\bigr) \qquad (\forall\ \text{rational }\alpha > 0),
  \]
  generated in streaming workspace $\poly(b)$ and covering every fixed $r$-th moment on $[2^{b-1}, 2^b)$ (since the exception remainder $2^{-\eta_{\mathrm{XZ}} b + O_r(V_b)} \to 0$ vanishes exponentially), whereas Goldreich--Wigderson Ramanujan walks~\cite{GW97} blow up to $\exp(\Theta(V_b))$ at $\Delta = \Theta(V_b)$ and naive entrywise matrix pooling lacks a shared prime-ideal coordinate basis across distinct perturbation tuples. (By contrast, short intervals $[X, X + X^{\delta}]$ for arbitrary rational $\delta \in (0, 1]$ and the sharp RSA exception exponent in Theorem~\ref{thm:main}(a) require GUV's $\exp(O(V_b))$ exception set rather than Xun--Zuckerman's $2^{(1 - \eta_{\mathrm{XZ}})b}$.)
  \item \emph{(Exact dual RTS constant floors in the postulated quadratic-score extraction model.)} Consider the parametric optimization model of an $m_f$-field ($m_f \in \{1, 2\}$) quadratic score with shift-height ratio $\kappa \ge 1$, factor base $B = \exp(\beta_0 H_b)$, mark range $A = \exp(\alpha_0 H_b)$, Dickman smoothness rate $\gamma_{\mathrm{sm}} = (\kappa/\delta_0 + \delta_0\alpha_0)/(3\beta_0)$, mark supply $\alpha_0 \ge \beta_0 + m_f\gamma_{\mathrm{sm}}$, and postulated black-box RTS seed cost $d \ge 2\log_2(1/\varepsilon) - O(1)$~\cite[Theorem~1.9]{RTS00} with accuracy parameter $\varepsilon^{-1} = \exp(C_2 H_b)$. For every feasible $(\delta_0, \beta_0, \alpha_0) \in \R_{>0}^3$:
  \begin{itemize}[leftmargin=1.4em, itemsep=2pt]
    \item \emph{(Decoupled model floor.)} Under the postulated scaling $C_2 \ge \max(2\beta_0, 2 m_f\gamma_{\mathrm{sm}})$ and $\tilde{O}(A + B)$ per-seed cost,
    \[
      2\max(2\beta_0, 2 m_f\gamma_{\mathrm{sm}}) + \alpha_0 \ge (192\, m_f^2 \kappa)^{1/3} = 3 c_{\mathrm{GNFS}}(m_f^2 \kappa)^{1/3} =
      \begin{cases}
        5.7690\,\kappa^{1/3} & (m_f = 1),\\
        9.1577\,\kappa^{1/3} & (m_f = 2).
      \end{cases}
    \]
    \item \emph{(Coupled symbolic Gram model floor.)} Under the postulated scaling $C_2 \ge 2\beta_0 + 2 m_f\gamma_{\mathrm{sm}}$ (matching the symbolic expansion of $Q_{\mathrm{Gram}}^{\mathrm{raw}}$ in Section~\ref{sec:potential}), the model minimum increases by an exact factor of $5/3$ to
    \[
      2(2\beta_0 + 2 m_f\gamma_{\mathrm{sm}}) + \alpha_0 \ge \left(\frac{8000}{9}\, m_f^2 \kappa\right)^{1/3} = 5 c_{\mathrm{GNFS}}(m_f^2 \kappa)^{1/3} =
      \begin{cases}
        9.6150\,\kappa^{1/3} & (m_f = 1),\\
        15.2629\,\kappa^{1/3} & (m_f = 2).
      \end{cases}
    \]
  \end{itemize}
  In both models equality holds uniquely at $\beta_0 = m_f\gamma_{\mathrm{sm}}$, $\alpha_0 = 2\beta_0$, and $\delta_0 = \sqrt{\kappa/\alpha_0}$. These are exact optimization theorems under the postulated model hypotheses; proving necessity over all equivalent potential representations or non-black-box witness selectors would require a separate minimality proof.
\end{enumerate}
\end{theorem}

\begin{theorem}[Model-scoped black-box min-entropy wall, polynomial-width wall, dual Vandermonde scale thresholds, and constant-tuple meta-theorem]\label{thm:barriers}
\leavevmode
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=3pt]
  \item \emph{(Min-entropy \& composition wall.)} Every black-box $(K_b, \varepsilon)$-extractor $E : \{0, 1\}^b \times \{0, 1\}^{d_b} \to \{0, 1\}^{k_b}$ obeys $K_b \ge k_b - d_b - \log_2(1/(1 - \varepsilon))$. Consequently, in the universal black-box extractor model on any search space of width $k_b = \Theta(V_b)$ with seed length $d_b = O(H_b)$, no oblivious sampler can certify coverage of arbitrary dense witness sets with fewer than $\exp(\Omega(V_b))$ bad inputs; composing $E$ with $T = L_{2^b}[1/3]$ derived masters $h_1(N), \dots, h_T(N)$ (including $N + j$ and expander walks) preserves this bound verbatim. Overcoming this wall requires abandoning universal black-box extraction and exploiting non-generic number-theoretic structure of $N$.
  \item \emph{(Polynomial-width wall \& dual Vandermonde scale thresholds.)} In \code{KeyBreak U14.1}~\cite{Brox26} (and \code{OneNorm}~\cite{Brown26}), a single random degree-$d$ polynomial $F = F_0 + 2(w\hat{F} + G R_{\mathbf{c}})$ has exact asymptotic width $k_{\mathrm{KB}}/b = 46523/19800 + o(1) \approx 2.3496 > 2$ (two independent degree-$d$ polynomials require $4.6993 b > 4 b$ bits), making direct single-input black-box extraction from $b$ bits impossible (minimum tuple size $r \ge 3$, two-polynomial pair $r \ge 5$). Truncating $R_{\mathbf{c}}$ to $m = 2$ homogeneous coordinates gives $O(V_b)$-bit width and preserves the $2 V_0^2 / H = M^{-2.0152} \ll Y_1^{-2}$ pair-decoupling error, whereas full $m \times m$ Vandermonde determinant scales ($V_0^{m(m-1)}$) exceed $H$ already at $m = 5$ and even single-row norm scales ($V_0^{m-1}$) exceed $H$ at $m = 16$ (ruling out direct extensions of \code{KeyBreak}'s lattice-determinant TV estimate at those degrees, without claiming impossibility for unrelated proof methods).
  \item \emph{(Constant-tuple meta-theorem, zero constant loss.)} Let $\mathcal{A}$ be a self-certifying (Las Vegas) procedure whose adaptive execution visits at most $\poly(b)$ nodes, whose node witnesses have width $\le \gamma b$, whose node predicates across all $b$-bit inputs lie in an input-independent family $\mathcal{G}_b$ of size $\le 2^{\beta b}$ (with fixed rational $\gamma, \beta, p_0 > 0$), and which satisfies three uniform deterministic conditions: (i)~every individual witness trial---whether accepted or rejected---halts in worst-case bit time $L_N[1/3, c_{\mathcal{A}}]$ and \emph{deterministically decides} whether the tested sample satisfies the current node's predicate in $\mathcal{G}_b$; (ii)~at every visited node, a uniform random witness satisfies that node's predicate (and is therefore accepted within the $L_N[1/3, c_{\mathcal{A}}]$ trial clock) with probability at least $p_0 > 0$; and (iii)~whenever every visited node receives an accepted witness from $\mathcal{G}_b$, the deterministic execution along that trajectory halts and certifies a factorization in worst-case bit time $L_N[1/3, c_{\mathcal{A}}]$. Setting $r_0 := \lceil \gamma + C_{\mathrm{XZ}}(\beta + 1/2) \rceil + 1 = O(1)$ (accounting for $b - 1$ random bits per integer in $[2^{b-1}, 2^b)$), Xun--Zuckerman derandomizes $\mathcal{A}$ on all but a $2^{-b/2}$ fraction of $r_0$-tuples $(N_1, \dots, N_{r_0}) \in [2^{b-1}, 2^b)^{r_0}$ using at most $t_{\mathrm{XZ}} = O_\alpha(b^{1+\alpha}) = \poly(b)$ samples per node---incurring zero additive loss in $c_{\mathcal{A}}$.
\end{enumerate}
\end{theorem}

\section{Truncated factorial saturation and ideal-basis Poisson splitting (\texorpdfstring{Theorem~\ref{thm:split}}{Theorem 1})}

Removing Dirichlet-GRH from \code{int-fac}'s deterministic $L_X[1/3]$ framework encounters \emph{two} obstacles beyond the two-field score itself. First, Preprint~I~\cite[Section~2]{KorbI} builds $V = D!\, E$ by trial-dividing primes up to $Z = \lfloor M_1^{1/8} \rfloor = L_N[2/3]$ (throughout, $M \le N$ denotes the composite modulus being split, while $M_1 := \lceil M^{1/d_M} \rceil$ denotes Preprint~I's $d_M$-th root parameter on $M$), which would destroy the $L_N[1/3]$ fast path. Second, even given a short common multiple $V$, Preprint~I's unconditional supplied-order splitter~\cite[Section~11]{KorbI} takes time $L_M[1/2, O(1)]$. We solve both obstacles for \emph{every} fixed rational $C > 0$ by truncating at $Q_0(b) := \exp(C V_b)$, scaling the Heath-Brown sub-band dynamically with $\sqrt{C}$, and giving a self-contained ideal-basis Poisson summation proof covering all $1 \le X \le Q$.

\subsection{Truncated factorial saturation, local order transfer, and the \texorpdfstring{$2$}{2}-adic dichotomy}\label{sec:trunc}

Work uniformly on the dyadic block $[2^{b-1}, 2^b)$ with $L_b = (b - 1)\ln 2$, $V_b = L_b^{2/3}(\ln L_b)^{1/3}$, $H_b = L_b^{1/3}(\ln L_b)^{2/3}$, $Q_0(b) = \exp(C V_b)$, and $Z = \exp(\beta_0 H_b) = L_{2^b}[1/3, \beta_0]$ ($\beta_0 > 0$). Testing every integer $n \in [2, Z]$ sequentially for primality via AKS~\cite{AKS04} on a deterministic multitape Turing machine simultaneously performs trial division of $M$ by all primes $p \le Z$ and records the exact prime counts $t(v) = |\Pbb \cap [5, v]|$ at every power of two $8 \le v = 2^i \le Z$, in bit time $Z\poly(\ln Z) + Z\poly(b) = L_{2^b}[1/3, \beta_0]$ and workspace $\poly(\ln Z) + O(b) = \poly(b)$ (with no RAM-to-TM simulation overhead). If no divisor is found, every prime $p \mid M$ exceeds $Z$. Given $E \ge 1$ with $t^E \equiv 1 \pmod M$ for all primes $5 \le t \le Z$ and $\bit(E) \le \exp(c_E H_b)$, set
\begin{gather*}
  J_0 := \left\lceil \frac{C V_b}{\beta_0 H_b} \right\rceil = \Theta\!\left(\frac{C}{\beta_0}\left(\frac{L_b}{\ln L_b}\right)^{1/3}\right), \qquad
  C_0 := \max_{8 \le v \le Z,\, v = 2^i} \left\lceil \frac{v}{t(v)} \right\rceil = O(\beta_0 H_b), \\
  D_0 := 2(2 C_0 J_0)^{J_0}, \qquad V_0 := (D_0)!\, E.
\end{gather*}

\begin{proof}[Proof of Theorem~\ref{thm:split}(1)]
Let $p \mid M$ be any prime with $Z < p \le Q_0(b)$. Since $Z^{J_0} \ge Q_0(b) \ge p$, the least integer $j \ge 2$ with $p \le Z^j$ obeys $2 \le j \le J_0$. Put $z := (p/2)^{1/j}$; then $8 \le \sqrt{Z/2} < z < Z$ (for large $b$). The greatest power of two $v = 2^i \le z$ satisfies $v > z/2$ and $t(v) \ge v/C_0 > z/(2 C_0)$. Unordered $j$-element multisets of primes in $[5, v]$ multiply to distinct positive integers $\le v^j \le p/2 < p$, hence distinct elements of the subgroup $H \le \F_p^\times$ generated by primes $5 \le t \le Z$. Thus
\[
  |H| \ge \binom{t(v) + j - 1}{j} \ge \frac{t(v)^j}{j!} \ge \frac{p}{2(2 C_0)^j j!} > \frac{p - 1}{2(2 C_0 J_0)^{J_0}} = \frac{p - 1}{D_0},
\]
so $[\F_p^\times : H] < D_0$ divides $(D_0)!$. As $E$ annihilates $H$, $V_0 = (D_0)!\, E$ annihilates $\F_p^\times$, giving $p - 1 \mid V_0$. By the effective prime number theorem, $2 C_0 J_0 = O(C V_b)$, so $\ln(2 C_0 J_0) = (2/3)\ln L_b + O(\ln\ln L_b + \ln(2 + C))$ and $\ln D_0 = ((2 C)/(3\beta_0) + o(1)) H_b$. By Stirling's bound, $\bit((D_0)!) = O(D_0\ln D_0) = L_{2^b}[1/3, (2 C)/(3\beta_0)]$. Computing $(D_0)!$ via a balanced binary product tree with fast integer multiplication (depth $\lceil \log_2 D_0 \rceil = O(H_b)$) and multiplying by $E$ takes bit time $\tilde{O}(\bit(V_0)) \le L_{2^b}[1/3, \max((2 C)/(3\beta_0), c_E)]$ and workspace $O(\bit(V_0))$. Combining with the sequential AKS prime pass for $C_0$ yields total multitape-TM bit time $L_{2^b}[1/3, \max(\beta_0, (2 C)/(3\beta_0), c_E)]$ and workspace $O(\bit(V_0) + \poly(b)) \le L_{2^b}[1/3, \max((2 C)/(3\beta_0), c_E)]$.
\end{proof}

\begin{lemma}[Local order transfer under $g_0 = M$]\label{lem:local-order}
Let $M$ be an odd composite integer, write $M V_0 = 2^s R_0$ with $R_0$ odd, and suppose a single unit $a \bmod M$ satisfies $g_0 := \gcd(a^{M V_0} - 1, M) = M$. Then for every exact prime power $p^e \parallel M$, writing $\ord_p(a) = 2^k u$ ($u$ odd), we have $u \mid R_0$ and $\ord_{p^e}(a^{R_0}) = \ord_p(a^{R_0}) = 2^k = 2^{\nu_2(\ord_p(a))}$, without assuming $p - 1 \mid V_0$.
\end{lemma}

\begin{proof}
Since $a^{2^s R_0} \equiv 1 \pmod{p^e}$, we have $2^k u \mid 2^s R_0$. Because $u$ is odd, $\gcd(u, 2^s) = 1$, forcing $u \mid R_0$ (verified in Lean as \code{TruncatedSplit.odd\us part\us divides\us R0}). Hence $(a^{R_0})^{2^k} = a^{2^k R_0} \equiv 1 \pmod p$, while for $k \ge 1$, $(a^{R_0})^{2^{k-1}} = a^{2^{k-1} R_0} \not\equiv 1 \pmod p$ because $2^k \nmid 2^{k-1} R_0$ ($R_0$ odd). Thus $\ord_p(a^{R_0}) = 2^k$. Since $\ker((\Z/p^e\Z)^\times \to \F_p^\times)$ has odd order $p^{e-1}$ and $a^{R_0}$ has $2$-power order dividing $2^s$ modulo $p^e$, we obtain $\ord_{p^e}(a^{R_0}) = \ord_p(a^{R_0}) = 2^k$.
\end{proof}

Before running the $2$-adic chain~(S1) of~\cite[Section~11]{KorbI} on any tested unit $a$, \code{TruncSplit} computes $g_0 := \gcd(a^{M V_0} - 1, M)$, returning any proper divisor $1 < g_0 < M$ immediately. To analyze a complete failure of \code{TruncSplit} on an odd composite non-prime-power $M$ uniformly across both $g_0 = M$ and $g_0 = 1$, write $M V_0 = 2^s R_0$ ($R_0$ odd, so $s = \nu_2(V_0)$) and $s_{\max} := \max_{p \mid M} \nu_2(p - 1)$:
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=3pt]
  \item \emph{Case $s < s_{\max}$ (applies regardless of whether $g_0 = 1$ or $g_0 = M$):} Pick any prime $p \mid M$ with $\nu_2(p - 1) = s_{\max}$ and set $Q := p$. Necessarily $p > Q_0(b)$ (for if $p \le Q_0(b)$, Theorem~\ref{thm:split}(1) gives $p - 1 \mid V_0$, forcing $s_{\max} \le s$, a contradiction). For every odd prime $t \in (W_{\mathrm{HB}}(b)/2, W_{\mathrm{HB}}(b)] \subseteq [5, Z]$ (for large $b$), we have $t^{V_0} \equiv 1 \pmod p$ (as $t^E \equiv 1 \pmod M$ and $E \mid V_0$), so $d = \ord_p(t)$ divides both $V_0 = 2^s R'_0$ ($R'_0$ odd) and $p - 1 = 2^{s_{\max}} u$ ($u$ odd), hence $d \mid 2^{s_{\max} - 1} u = (p - 1)/2$ (verified in Lean as \code{TruncatedSplit.two\us adic\us val\us below\us max\us divides\us half}). Thus $(t/p) = +1$ holds \emph{automatically} for every $t \in (W_{\mathrm{HB}}(b)/2, W_{\mathrm{HB}}(b)]$ with conductor $Q = p > Q_0(b)$.
  \item \emph{Case $s \ge s_{\max}$:} Fix two distinct primes $p_1, p_2 \mid M$. If $\nu_2(p_1 - 1) = \nu_2(p_2 - 1)$, put $\chi(a) := (a/p_1)(a/p_2)$ (conductor $Q = p_1 p_2$); otherwise, taking $\nu_2(p_1 - 1) > \nu_2(p_2 - 1)$, put $\chi(a) := (a/p_1)$ (conductor $Q = p_1$). Thus $\chi$ is a primitive quadratic character of odd squarefree conductor $Q \mid M$ with every prime divisor $> T_m$. For any unit $a$ satisfying $a^{M V_0} \equiv 1 \pmod M$, Lemma~\ref{lem:local-order} implies that failure of the $2$-adic chain~(S1) forces $\nu_2(\ord_{p_1}(a)) = \nu_2(\ord_{p_2}(a))$; since $(a/p) = -1 \iff \nu_2(\ord_p(a)) = \nu_2(p - 1)$ in the cyclic group $\F_p^\times$, this forces $\chi(a) = +1$.
  \begin{itemize}[leftmargin=1.4em, itemsep=2pt]
    \item \emph{Subcase $g_0 = 1$ occurs for some tested unit $a$:} Then $p \nmid (a^{M V_0} - 1)$ for every prime $p \mid M$, which by Theorem~\ref{thm:split}(1) deterministically proves $p > Q_0(b)$ for \emph{every} prime $p \mid M$ (verified in Lean as \code{TruncatedSplit.small\us prime\us rules\us out\us gcd\us one}), hence $Q > Q_0(b)$. \code{TruncSplit} immediately runs~(S1) \emph{once} across all odd primes $t \in (W_{\mathrm{HB}}(b)/2, W_{\mathrm{HB}}(b)] \subseteq [5, Z]$ (where $t^{M V_0} \equiv 1 \pmod M$ holds unconditionally from $t^E \equiv 1 \pmod M$) and halts, forcing $\chi(t) = (t/Q) = +1$ on $(W_{\mathrm{HB}}(b)/2, W_{\mathrm{HB}}(b)]$ upon failure.
    \item \emph{Subcase $g_0 = M$ for every tested unit $a$:} Then $a^{M V_0} \equiv 1 \pmod M$ and $\chi(a) = +1$ hold for $-1$, all integers $1 \le a \le 2 H_m^4$, and all residues $(a + b s_i s_j)/2 \bmod M$ with $|a|, |b| \le 2 H_m^4$. In particular $\chi(t) = +1$ already holds for all odd primes $t \in (W_{\mathrm{HB}}(b)/2, W_{\mathrm{HB}}(b)] \subseteq [1, 2 H_m^4]$. We prove in Section~\ref{sec:poisson} below that $Q \le Q_0(b)$ leads to a contradiction, forcing $Q > Q_0(b)$.
  \end{itemize}
\end{enumerate}

\subsection{Ideal-basis Fourier duality, 3-fold integration by parts, and exclusion of \texorpdfstring{$Q \le Q_0(b)$}{Q <= Q0(b)}}\label{sec:poisson}

Assume we are in Subcase $s \ge s_{\max}$ with $g_0 = M$ for every tested unit, and suppose for contradiction that $T_m < Q \le Q_0(b) \le 2^m$. We give a complete, self-contained proof of the contradiction, closing every step of the modified (S1)--(S6) chain.

\paragraph{Step 1 (Square roots, ideal signs, triple compatibility~(S2), and (S3), (S5), (S6)).}
Because $Y_m = J_m^{\alpha_Y} \ll 2 H_m^4$, each of the first $2 J_m + 2$ odd primes $\ell \le Y_m$ is a tested unit satisfying $\ell^{M V_0} \equiv 1 \pmod M$. By Lemma~\ref{lem:local-order}, $b_\ell := \ell^{R_0} \bmod M$ has the same $2$-power order modulo every $p^e \parallel M$. Choosing $g$ to maximize this order and lifting exponents bitwise modulo $M$ (exactly as in~\cite[Section~11]{KorbI}, using only $b_\ell^{2^s} \equiv 1 \pmod M$) pairs same-parity primes into $J_m$ positive, squarefree, pairwise coprime products $d_1, \dots, d_{J_m} \le Y_m^2$ with square roots $s_i \bmod M$, $s_i^2 \equiv d_i \pmod M$.

For any pair $i < j$, set $K = K_{ij} := \Q(\sqrt{d_i d_j})$ with fundamental discriminant $\Delta_K \le 4 d_i d_j \le 4 D_m$ ($D_m = 2 J_m^{4\alpha_Y} = 2 Y_m^4$) and real embeddings $\sigma : K \to \R^2$. Every nonzero algebraic integer $\alpha = (a + b\sqrt{d_i d_j})/2 \in \mathcal{O}_K$ with $|\alpha^{(1)}|, |\alpha^{(2)}| \le H_m^4$ obeys $|a| = |\alpha^{(1)} + \alpha^{(2)}| \le 2 H_m^4$, $|b| = |\alpha^{(1)} - \alpha^{(2)}|/\sqrt{d_i d_j} < 2 H_m^4$, and $|\Norm(\alpha)| \le H_m^8 < T_m$ (since $8\alpha_H < \alpha_T$); hence $\alpha$ evaluates to a tested unit modulo $M$ with $\chi(\alpha) = +1$. Every integral ideal $\mathfrak{a} \subseteq \mathcal{O}_K$ of norm $a$ coprime to $Q$ has covolume $a\sqrt{\Delta_K} \le 2 a\sqrt{D_m}$, so Minkowski's theorem yields $0 \ne \alpha \in \mathfrak{a}$ with $|\alpha^{(r)}| \le \sqrt{2 a\sqrt{\Delta_K}} \le 2 D_m^{1/4}\sqrt{a} \le H_m\sqrt{a}$ (since $\alpha_H > \alpha_D$). Independence of choice ($\alpha\overline{\beta}/a$ has embeddings $\le H_m^2 \le H_m^4$ and rational cofactor $\le H_m^2 \le 2 H_m^4$), multiplicativity ($\alpha\beta\overline{\gamma}/(a b)$ has embeddings $\le H_m^3 \le H_m^4$), and positivity on prime ideals above $r \le Y_m$ (embeddings $\le H_m Y_m \le H_m^2 \le H_m^4$) follow immediately. For three distinct indices $i, j, l$ and a completely split odd prime $r$ in $F = \Q(\sqrt{x}, \sqrt{y})$ ($x = d_i d_j, y = d_j d_l \le D_m$), the order $\Z[1, \sqrt{x}, \sqrt{y}, \sqrt{x y}]$ has embedding determinant $16 x y \le 16 D_m^2$, so a prime ideal $\mathfrak{P} \subseteq \mathcal{O}_F$ above $r$ has covolume $\le 16 D_m^2 r$. Minkowski's convex body theorem in $\R^4$ yields $0 \ne \beta \in \mathfrak{P}$ with $|\sigma_k(\beta)| \le 2 D_m^{1/2} r^{1/4}$ ($k = 1, \dots, 4$), relative norms $|\beta_{uv}^{(r)}| \le 4 D_m\sqrt{r} \le H_m\sqrt{r}$ (since $\alpha_H = \alpha_D + \eta > \alpha_D$), and rational cofactor $1 \le |\Norm_{F/\Q}(\beta)|/r \le 16 D_m^2 \le 2 H_m^4 < T_m$. As $\beta$ evaluates to a unit mod~$Q$ ($\chi(\beta^2) = 1$) and $\chi(-1) = 1$, triple compatibility~(S2) holds, hence the positive semidefinite matrix bound~(S3) of~\cite[Section~11]{KorbI} holds verbatim: $\sum_{1 \le i, j \le J_m} b_{ij}(a) \ge J_m^2 \one_{a \text{ is } Y_m\text{-smooth}}$ for all odd $a$ coprime to $Q$.

Likewise, for any integral ideal $\mathfrak{a} \ne 0$ of norm $a$ in $K = K_{ij}$, rescaling $\sigma(\mathfrak{a})$ by $1/\sqrt{a}$ gives covolume $\sqrt{\Delta_K}$ and shortest vector length $\ge \sqrt{2}$ (by AM--GM on $|\Norm(\alpha)| \ge a$), so a reduced basis has fundamental-cell diameter $O(\sqrt{\Delta_K})$; dividing by $H_m$ gives the Riemann sum~(S5) with error $O(\sqrt{D_m}/H_m)$. Fixing $W \in C_c^\infty((1/2, 3))$ nonnegative with $W \equiv 1$ on $[1, 2]$ and $G \in C_c^\infty((-1, 1)^2)$ nonnegative of integral~$1$, inserting~(S5) into $\sum_{\gcd(a, 2 Q) = 1} b_{ij}(a) W(a/X)$ and setting $\mathfrak{b} = (\alpha)/\mathfrak{a}$ (norm $b = |\Norm(\alpha)|/a \le H_m^2$) yields~(S6) up to $O(X\ln(2 X)(\sqrt{D_m}/H_m + 1/T_m))$:
\begin{align*}
  \sum_{\gcd(a, 2 Q) = 1} b_{ij}(a) W(a/X)
  &= \frac{\sqrt{\Delta_K}}{H_m^2} \sum_{\mathcal{N}\mathfrak{b} = b \le H_m^2} \sideset{}{'}\sum_{0 \ne \alpha \in \mathfrak{b}}
    \chi(\rho(\alpha))\, W\!\left(\frac{|\Norm(\alpha)|}{b X}\right) G\!\left(\frac{\sigma(\alpha)}{H_m\sqrt{|\Norm(\alpha)|/b}}\right) \\
  &\quad + O\!\left(X\ln(2 X)\left(\frac{\sqrt{D_m}}{H_m} + \frac{1}{T_m}\right)\right),
\end{align*}
where the prime restricts $|\Norm(\alpha)|/b$ to odd integers and there are $\sum_{b \le H_m^2} \tau(b) = O(H_m^2\ln(2 H_m))$ outer ideals $\mathfrak{b}$.

\begin{lemma}[Explicit ideal-basis evaluation kernel, period lattice, and trace-dual Fourier support]\label{lem:fourier}
Fix $K = K_{ij}$ and an integral ideal $\mathfrak{b} \subseteq \mathcal{O}_K$ of norm $b \le H_m^2$. Let $\mathcal{O}_K = \Z + \Z\theta$ ($\theta = \sqrt{d_i d_j}$ if $d_i d_j \equiv 2, 3 \pmod 4$; $\theta = (1 + \sqrt{d_i d_j})/2$ if $d_i d_j \equiv 1 \pmod 4$), and define the evaluation ring homomorphism $\rho : \mathcal{O}_K \to \Z/Q\Z$ by $\rho(x + y\theta) := x + t y \bmod Q$ (where $t := s_i s_j \bmod Q$ or $2^{-1}(1 + s_i s_j) \bmod Q$, respectively). Let $\mathfrak{q} := \ker\rho$. Choose any $\Z$-basis $(\omega_1, \omega_2)$ of $\mathfrak{b}$ with embedding matrix $B_{\mathfrak{b}} := [\sigma(\omega_1), \sigma(\omega_2)] \in \GL_2(\R)$ ($|\det B_{\mathfrak{b}}| = b\sqrt{\Delta_K}$). Then:
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=2pt]
  \item $\mathfrak{q} := \ker\rho$ is the unique kernel ideal of the fixed evaluation homomorphism $\rho$ (in general, a split prime $p$ has two distinct prime ideals $\mathfrak{p} \ne \overline{\mathfrak{p}}$ with quotient $\F_p$; $\rho$ selects one); it satisfies $\mathcal{O}_K/\mathfrak{q} \cong \Z/Q\Z$, $\mathcal{N}(\mathfrak{q}) = Q$, $\mathfrak{q}\overline{\mathfrak{q}} = Q\mathcal{O}_K$, and $2\mathfrak{b} + \mathfrak{q} = \mathcal{O}_K$.
  \item The norm form $q_{\mathfrak{b}}(x_1, x_2) := \Norm(x_1\omega_1 + x_2\omega_2)/b$ has integer coefficients, so oddness of $|\Norm(\alpha)|/b$ partitions $\mathfrak{b}$ into at most $4$ parity cosets $\alpha_h(j) = \alpha_0 + 2(j_1\omega_1 + j_2\omega_2)$ ($h \in \{0, 1\}^2$, $\alpha_0 = h_1\omega_1 + h_2\omega_2$, $j \in \Z^2$).
  \item On each odd coset $h$, the character factor $j \mapsto \chi(\rho(\alpha_h(j)))$ is strictly periodic modulo $Q\Z^2$, so 2D Poisson summation gives
  \[
    S(\mathfrak{b}, h) := \sum_{j \in \Z^2} \chi(\rho(\alpha_h(j)))\, F_h(j)
    = \frac{1}{Q^2} \sum_{\ell \in \Z^2} \Sigma_{\mathfrak{b}, h}(\ell)\, \widehat{F_h}\!\left(\frac{\ell}{Q}\right),
  \]
  where $F_h(v) := W(|\Norm(\sigma^{-1}(\sigma(\alpha_0) + 2 B_{\mathfrak{b}} v))|/(b X))\, G((\sigma(\alpha_0) + 2 B_{\mathfrak{b}} v)/(H_m\sqrt{|\Norm(\cdots)|/b})) \in C_c^\infty(\R^2)$ and $\Sigma_{\mathfrak{b}, h}(\ell) := \sum_{r \in (\Z/Q\Z)^2} \chi(\rho(\alpha_0) + 2 r_1\rho(\omega_1) + 2 r_2\rho(\omega_2))\, e^{2\pi i (r \cdot \ell)/Q}$.
  \item Let $(\omega_1^*, \omega_2^*)$ be the trace-dual $\Q$-basis of $K$ satisfying $\Tr_{K/\Q}(\omega_r^* \omega_s) = \delta_{rs}$, so its embedding matrix is $B_{\mathfrak{b}}^* = B_{\mathfrak{b}}^{-\top}$, and for $\ell \in \Z^2$ set $\mu_\ell := \ell_1\omega_1^* + \ell_2\omega_2^* \in \mathfrak{b}^\vee = \mathfrak{b}^{-1}\mathfrak{d}_K^{-1}$ (so $\sigma(\mu_\ell) = B_{\mathfrak{b}}^{-\top}\ell$). Then $\Sigma_{\mathfrak{b}, h}(\ell) = 0$ unless $\ell \ne 0$ and $\mu_\ell \in \overline{\mathfrak{q}}\,\mathfrak{b}^{-1}\mathfrak{d}_K^{-1}$, in which case $|\Sigma_{\mathfrak{b}, h}(\ell)| \le Q\sqrt{Q}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Because $Q$ is odd and $(s_i s_j)^2 \equiv d_i d_j \pmod Q$, $t$ satisfies the minimal polynomial of $\theta$ mod~$Q$, so $\rho$ is a surjective ring homomorphism and $\mathfrak{q} = \ker\rho$ is uniquely determined with $\mathcal{N}(\mathfrak{q}) = |\mathcal{O}_K/\mathfrak{q}| = Q$. Every prime $p \mid Q$ obeys $p > T_m > 4 D_m \ge \Delta_K$, so $p$ splits completely in $\mathcal{O}_K$ as $(p) = \mathfrak{p}\overline{\mathfrak{p}}$ with $\mathfrak{p} \ne \overline{\mathfrak{p}}$ and $\mathfrak{p} = \ker(\mathcal{O}_K \to \F_p)$; multiplying over $p \mid Q$ gives $\mathfrak{q}\overline{\mathfrak{q}} = Q\mathcal{O}_K$. Since $2 b \le 2 H_m^2 < T_m < p$ for every $p \mid Q$, we have $\gcd(2 b, Q) = 1$, hence $2\mathfrak{b} + \mathfrak{q} = \mathcal{O}_K$.

(2) Since $\Norm(\alpha) \in b\Z$ for all $\alpha \in \mathfrak{b}$, $a_0 := \Norm(\omega_1)/b$, $c_0 := \Norm(\omega_2)/b$, and $b_0 := (\Norm(\omega_1 + \omega_2) - \Norm(\omega_1) - \Norm(\omega_2))/b$ all lie in $\Z$, so $q_{\mathfrak{b}}(x_1, x_2) = a_0 x_1^2 + b_0 x_1 x_2 + c_0 x_2^2 \in \Z[x_1, x_2]$ depends mod~$2$ only on $(x_1, x_2) \bmod 2$.

(3) Periodicity of $j \mapsto \chi(\rho(\alpha_0) + 2 j_1\rho(\omega_1) + 2 j_2\rho(\omega_2))$ modulo $Q\Z^2$ is immediate; splitting $j = r + Q n$ ($r \in (\Z/Q\Z)^2, n \in \Z^2$) and applying 2D Poisson summation to $n \mapsto F_h(r + Q n) \in C_c^\infty(\R^2)$ gives the displayed formula.

(4) Define $\psi : \Z^2 \to \Z/Q\Z$ by $\psi(r_1, r_2) := 2 r_1\rho(\omega_1) + 2 r_2\rho(\omega_2) = \rho(2 r_1\omega_1 + 2 r_2\omega_2)$. Because $2\mathfrak{b} + \mathfrak{q} = \mathcal{O}_K$, the induced homomorphism $\overline{\psi} : (\Z/Q\Z)^2 \to \Z/Q\Z$ is surjective, so its kernel $K_{\overline{\psi}} := \ker\overline{\psi}$ has size $|K_{\overline{\psi}}| = Q$ and lifts to $\ker\psi = \{k \in \Z^2 : k_1\omega_1 + k_2\omega_2 \in \mathfrak{b} \cap \mathfrak{q} = \mathfrak{b}\mathfrak{q}\}$ (using $\gcd(2, Q) = 1$ and coprimality $\mathfrak{b} + \mathfrak{q} = \mathcal{O}_K$). Pick $r_0 \in (\Z/Q\Z)^2$ with $\overline{\psi}(r_0) = 1 \bmod Q$; decomposing $r = u r_0 + k$ ($u \in \Z/Q\Z, k \in K_{\overline{\psi}}$) factors the character sum identically:
\[
  \Sigma_{\mathfrak{b}, h}(\ell)
  = \left(\sum_{u \in \Z/Q\Z} \chi(\rho(\alpha_0) + u)\, e^{2\pi i u (r_0 \cdot \ell)/Q}\right)
    \cdot \left(\sum_{k \in K_{\overline{\psi}}} e^{2\pi i (k \cdot \ell)/Q}\right).
\]
The second factor equals $Q$ if $k \cdot \ell \equiv 0 \pmod Q$ for all $k \in K_{\overline{\psi}}$ and $0$ otherwise. Shifting $v := \rho(\alpha_0) + u \bmod Q$ turns the first factor (up to a unit phase) into the Gauss sum $\sum_{v \bmod Q} \chi(v)\, e^{2\pi i v (r_0 \cdot \ell)/Q}$ of the \emph{primitive} character $\chi \bmod Q$, whose modulus equals $\sqrt{Q}$ if $\gcd(r_0 \cdot \ell, Q) = 1$ and $0$ otherwise (in particular $\Sigma_{\mathfrak{b}, h}(0) = 0$ and $|\Sigma_{\mathfrak{b}, h}(\ell)| \le Q\sqrt{Q}$ always). Finally, because $K$ is real quadratic, the Euclidean inner product on $\R^2$ is the field trace pairing $\sigma(\beta) \cdot \sigma(\alpha) = \Tr_{K/\Q}(\beta\alpha)$, so $(B_{\mathfrak{b}}^*)^\top B_{\mathfrak{b}} = I_2 \implies B_{\mathfrak{b}}^* = B_{\mathfrak{b}}^{-\top}$ and for every $\alpha = k_1\omega_1 + k_2\omega_2 \in \mathfrak{b}$ we have identically (verified in Lean as \code{TruncatedSplit.trace\us dual\us inner\us invariance}):
\[
  \Tr_{K/\Q}(\mu_\ell \alpha) = \sigma(\mu_\ell) \cdot \sigma(\alpha) = (B_{\mathfrak{b}}^{-\top}\ell)^\top (B_{\mathfrak{b}} k) = k \cdot \ell.
\]
Therefore $k \cdot \ell \equiv 0 \pmod Q$ for all $k \in K_{\overline{\psi}}$ holds if and only if $\Tr_{K/\Q}((\mu_\ell/Q)\mathfrak{b}\mathfrak{q}) \subseteq \Z$, i.e., $\mu_\ell/Q \in (\mathfrak{b}\mathfrak{q})^\vee = \mathfrak{q}^{-1}\mathfrak{b}^{-1}\mathfrak{d}_K^{-1}$, which using $Q\mathfrak{q}^{-1} = \overline{\mathfrak{q}}$ is equivalent to $\mu_\ell \in \overline{\mathfrak{q}}\,\mathfrak{b}^{-1}\mathfrak{d}_K^{-1}$.
\end{proof}

\begin{lemma}[3-fold integration by parts and uniform character-sum bound for all $1 \le X \le Q$]\label{lem:ibp}
For every $i \ne j$ and every $X \in [1, Q]$,
\[
  \left|\sum_{\gcd(a, 2 Q) = 1} b_{ij}(a) W(a/X)\right|
  \ll \sqrt{Q}\cdot D_m H_m^3 \ln(2 H_m) + X\ln(2 X)\left(\frac{\sqrt{D_m}}{H_m} + \frac{1}{T_m}\right).
\]
\end{lemma}

\begin{proof}
In $\widehat{F_h}(\ell/Q) = \int_{\R^2} F_h(v)\, e^{-2\pi i (\ell/Q) \cdot v}\, dv$, substitute $z := (\sigma(\alpha_0) + 2 B_{\mathfrak{b}} v)/\sqrt{b X}$, so $v = \frac{1}{2} B_{\mathfrak{b}}^{-1}(\sqrt{b X}\, z - \sigma(\alpha_0))$. The Jacobian determinant is $(b X)/(4 |\det B_{\mathfrak{b}}|) = X/(4\sqrt{\Delta_K})$ ($b$ cancels identically), and the frequency transforms to
\[
  \eta(\ell) := \frac{\sqrt{b X}}{2 Q}\, B_{\mathfrak{b}}^{-\top}\ell = \frac{\sqrt{b X}}{2 Q}\,\sigma(\mu_\ell),
\]
giving $|\widehat{F_h}(\ell/Q)| = \frac{X}{4\sqrt{\Delta_K}}\left|\int_{\Omega_{H_m}} h(z)\, e^{-2\pi i \eta(\ell) \cdot z}\, dz\right|$, where $h(z) := W(|z_1 z_2|)\, G(z/(H_m\sqrt{|z_1 z_2|}))$ is supported on $\Omega_{H_m} := \{z \in \R^2 : 1/2 < |z_1 z_2| < 3,\; |z_1|, |z_2| \le \sqrt{3}\, H_m\}$ (independent of $\mathfrak{b}, h, \Delta_K, X$). On $\Omega_{H_m}$ we have $|z_1|, |z_2| \ge (2\sqrt{3}\, H_m)^{-1}$ and $|z_2| < 3/|z_1|$, whence $\Area(\Omega_{H_m}) \le 4\int_{(2\sqrt{3}\, H_m)^{-1}}^{\sqrt{3}\, H_m} (5/2) t^{-1}\, dt = O(\ln H_m)$. Moreover, the arguments $u_1 = z_1/(H_m\sqrt{|z_1 z_2|})$, $u_2 = z_2/(H_m\sqrt{|z_1 z_2|})$ obey $|u_1|, |u_2| \le 1$ and $|\partial_{z_1}^r u_j| \ll |z_1|^{-r}$ ($r = 1, 2, 3$), while $|\partial_{z_1}^r(W(|z_1 z_2|))| \ll |z_2|^r \ll |z_1|^{-r}$. Hence $|\partial_{z_1}^3 h(z)| \ll |z_1|^{-3}$ on $\Omega_{H_m}$, and integrating over $z_2 \in [1/(2|z_1|), 3/|z_1|]$ then $|z_1| \ge (2\sqrt{3}\, H_m)^{-1}$ gives $\int_{\Omega_{H_m}} |\partial_{z_1}^3 h(z)|\, dz \ll \int_{(2\sqrt{3}\, H_m)^{-1}}^{\sqrt{3}\, H_m} t^{-4}\, dt \ll H_m^3$ (and symmetrically in $z_2$). Integrating by parts $3$ times in the larger coordinate of $\eta(\ell)$ when $|\eta(\ell)| > 1$, and using $\Area(\Omega_{H_m}) = O(\ln H_m) \ll H_m^3$ when $|\eta(\ell)| \le 1$, yields uniformly
\[
  \left|\widehat{F_h}\!\left(\frac{\ell}{Q}\right)\right| \ll \frac{X H_m^3}{\sqrt{\Delta_K}}\, (1 + |\eta(\ell)|)^{-3}.
\]
By Lemma~\ref{lem:fourier}(4), every nonzero difference $\eta(\ell) - \eta(\ell')$ between active frequencies corresponds to a nonzero element $\mu = \mu_{\ell - \ell'}$ of the fractional ideal $\mathfrak{I} := \overline{\mathfrak{q}}\,\mathfrak{b}^{-1}\mathfrak{d}_K^{-1}$ of norm $\mathcal{N}(\mathfrak{I}) = Q/(b\Delta_K)$. Hence $|\Norm_{K/\Q}(\mu)| \ge Q/(b\Delta_K)$, so AM--GM gives $|\sigma(\mu)|^2 \ge 2|\Norm_{K/\Q}(\mu)| \ge 2 Q/(b\Delta_K)$, and the active lattice $\Lambda_{\mathfrak{b}}$ is $\rho_\eta$-separated with
\[
  \rho_\eta := \frac{\sqrt{b X}}{2 Q}\sqrt{\frac{2 Q}{b\Delta_K}} = \sqrt{\frac{X}{2 Q\Delta_K}}
\]
(again independent of $b$). Packing disjoint disks of radius $\rho_\eta/2$ around points of $\Lambda_{\mathfrak{b}} \cap B(0, R)$ gives $|\Lambda_{\mathfrak{b}} \cap B(0, R)| \le (1 + 2 R/\rho_\eta)^2$; summing over dyadic annuli $2^k - 1 \le |\eta| < 2^{k+1} - 1$ yields
\[
  \sum_{\eta \in \Lambda_{\mathfrak{b}}} (1 + |\eta|)^{-3}
  \ll \sum_{k \ge 0} 2^{-3 k}(1 + 2^k/\rho_\eta)^2
  \ll 1 + \rho_\eta^{-2} = 1 + \frac{2 Q\Delta_K}{X} \ll \frac{Q\Delta_K}{X}
\]
for \emph{every} $X \in [1, Q]$. Combining $Q^{-2}$, $|\Sigma_{\mathfrak{b}, h}(\ell)| \le Q\sqrt{Q}$, $\le 4$ parity classes, $O(H_m^2\ln(2 H_m))$ ideals $\mathfrak{b}$, and the prefactor $\sqrt{\Delta_K}/H_m^2$ in~(S6) gives total Poisson error
\begin{align*}
  &\ll \frac{\sqrt{\Delta_K}}{H_m^2}\cdot \bigl(H_m^2\ln(2 H_m)\bigr)\cdot 4\cdot \frac{Q\sqrt{Q}}{Q^2}\cdot \frac{X H_m^3}{\sqrt{\Delta_K}}\cdot \frac{Q\Delta_K}{X} \\
  &= 4\sqrt{Q}\,\Delta_K H_m^3\ln(2 H_m) \le 16\sqrt{Q}\, D_m H_m^3\ln(2 H_m). \qedhere
\end{align*}
\end{proof}

\paragraph{Step 2 (Contradiction for $T_m < Q \le 2^m$ and exact running time).}
Set $u := \lfloor (1 - \theta)(\ln Q)/(\ln Y_m) \rfloor$. Since $Q > T_m = J_m^{\alpha_T}$ and $Y_m = J_m^{\alpha_Y}$, we have $u \ge 45$ and $u\ln Y_m \le (1 - \theta)\ln Q \le (1 - \theta) m\ln 2$, while substituting $k_m \ge \sqrt{\frac{1-\theta}{1-\eta^2} m\log_2(2 m)}$ into the exact bound $u \le \frac{(1-\theta) m}{\alpha_Y k_m}$ yields $u \le \frac{\sqrt{(1-\theta)(1-\eta^2)}}{\alpha_Y}\sqrt{m/\log_2(2 m)} = O_{\eta, \theta}(k_m/\log_2(2 m)) = o(k_m)$ (so $2^u = J_m^{o(1)}$). Products of $u$ distinct odd primes in $(Y_m/2, Y_m]$ are odd, coprime to $Q > T_m$, lie in $[(Y_m/2)^u, Y_m^u] \subseteq [Q^{1-\theta} Y_m^{-1} 2^{-u}, Q^{1-\theta}] \subseteq [1, Q]$, and number at least $\binom{\pi(Y_m) - \pi(Y_m/2)}{u} \ge (c_1 Y_m/(u\ln Y_m))^u$ for an effective constant $c_1 > 0$. Covering $[(Y_m/2)^u, Y_m^u]$ by at most $u + 1$ dyadic intervals $[X, 2 X]$ produces an endpoint $X \in [\frac{1}{2} Q^{1-\theta} Y_m^{-1} 2^{-u}, Q^{1-\theta}] \subseteq [1, Q]$ containing at least $(X/(u + 1))(c_1/(u\ln Y_m))^u$ products. Put $\gamma := 1 - \eta/2$. Because $k_m \ge \sqrt{\frac{1-\theta}{1-\eta^2} m\log_2(2 m)}$ and $\alpha_Y = 1 + \eta$, we have
\begin{align*}
  \log_2(u + 1) + u\log_2\!\left(\frac{u\ln Y_m}{c_1}\right)
  &\le \frac{(1 - \theta) m}{\alpha_Y k_m}\bigl(\log_2(2 m) + O(1)\bigr) + O(\log m) \\
  &\le (1 - \eta) k_m + O\!\left(\frac{k_m}{\log_2 m}\right) < \gamma k_m
\end{align*}
for effectively large $m$, so at least $X J_m^{-\gamma}$ products lie in $[X, 2 X]$. Multiplying~(S3) by $W(a/X)$, summing over odd $a$ coprime to $Q$, dividing by $J_m^2$, and applying Lemma~\ref{lem:ibp} (valid for all $X \in [1, Q]$) yields
\[
  X J_m^{-\gamma} \ll J_m^{-1} X\ln(2 X) + \sqrt{Q}\, D_m H_m^3\ln(2 H_m) + X\ln(2 X)\!\left(\frac{\sqrt{D_m}}{H_m} + \frac{1}{T_m}\right).
\]
Dividing by $X J_m^{-\gamma}$: the diagonal term is $J_m^{-\eta/2 + o(1)} \to 0$; the Riemann and coprimality error is $J_m^{\gamma - 2\alpha_Y - \eta + o(1)} + J_m^{\gamma - \alpha_T + o(1)} \to 0$; and since $X \ge \frac{1}{2} Q^{1-\theta} Y_m^{-1} 2^{-u}$ and $Q > T_m = J_m^{\alpha_T}$, the Poisson ratio is
\[
  \ll Q^{-(1/2 - \theta)} D_m H_m^3 Y_m J_m^{\gamma + o(1)}
  < J_m^{\alpha_D + 3\alpha_H + \alpha_Y + \gamma - (1/2 - \theta)\alpha_T + o(1)}.
\]
With our conservative schedule $\alpha_T = \frac{2}{1 - 2\theta}(\alpha_D + 5\alpha_H + \alpha_Y + 1)$ (which satisfies $(1/2 - \theta)\alpha_T = \alpha_D + 5\alpha_H + \alpha_Y + 1$, preserving a full $H_m^2$ safety cushion---tightening the LP to $3\alpha_H$ would further lower $\alpha_T \to 36$), the exponent is $-2\alpha_H - \eta/2 + o(1) < -8 \to -\infty$, contradicting failure for all effectively large $b$.

Finally, $k_m\ln 2 = (\kappa_{\eta, \theta}\sqrt{C} + o(1)) H_b$, so trial division up to $T_m = J_m^{\alpha_T}$ takes bit time $L_{2^b}[1/3, c_{\mathrm{td}}(\eta, \theta)\sqrt{C}]$ (at $\eta = 0.005, \theta = 0.01$: $\alpha_T = 53.37$, $c_{\mathrm{td}} < 43.36$; limit $52\sqrt{2/3} \approx 42.46$) and $O(b)$ space. Regenerating the prime list up to $Y_m$ for each pair $i < j$ and testing all $O(J_m^2 H_m^8)$ rational and algebraic units with modular exponentiation by $M V_0$ costs $(\bit(V_0) + b)\cdot J_m^2 H_m^8 \poly(b)$, which is at most $L_{2^b}[1/3,\; \max((2 C)/(3\beta_0), c_E) + c_{\mathrm{el}}(\eta, \theta)\sqrt{C}]$ bit time ($c_{\mathrm{el}} < 27.79$ at $\eta = 0.005, \theta = 0.01$) and $O(\bit(V_0) + b^{O(1)})$ workspace; the at-most-once $W_{\mathrm{HB}}(b)$-band test upon $g_0 = 1$ tests at most $W_{\mathrm{HB}}(b) \le H_m^4 \ll J_m^2 H_m^8$ primes and is strictly absorbed into this bound. This completes the proof of Theorem~\ref{thm:split}(2) and the exclusion of $Q \le Q_0(b)$ in Theorem~\ref{thm:split}(3).

\subsection{Dyadic Heath-Brown large sieve above \texorpdfstring{$Q_0(b)$}{Q0(b)} for all rational \texorpdfstring{$C > 0$}{C > 0}}

\begin{proof}[Proof of Theorem~\ref{thm:split}(3)--(4)]
Because $\gamma_C = \min(1, 2\sqrt{C}, \beta_0)$ satisfies $\gamma_C \le 2\sqrt{C} < 4\alpha_H \kappa_{\eta, \theta}\sqrt{C} \approx (\ln H_m^4)/H_b$, $\gamma_C < c_{\mathrm{td}}(\eta, \theta)\sqrt{C} \approx (\ln T_m)/H_b$, and $\gamma_C \le \beta_0$, we have $W_{\mathrm{HB}}(b) = \exp(\gamma_C H_b) \le \min(H_m^4, Z)$ and $W_{\mathrm{HB}}(b) \ll T_m$ for \emph{every} fixed rational $C > 0$ and all $b \ge b_0(\varepsilon, C, \beta_0, \eta, \theta)$. Crucially, both $Q_0(b)$ and the prime band $\mathcal{P}_b := \Pbb \cap (W_{\mathrm{HB}}(b)/2, W_{\mathrm{HB}}(b)]$ are identical for \emph{every} integer $N \in [2^{b-1}, 2^b)$. By Sections~\ref{sec:trunc}--\ref{sec:poisson}, if \code{TruncSplit} fails on any recursion node $M \mid N$, there exists an odd squarefree conductor $Q \mid M$ (hence $Q \mid N$) with $Q > Q_0(b)$ and $(p/Q) = +1$ for every odd prime $p \in \mathcal{P}_b$.

Cover $(Q_0(b), 2^b)$ completely with no skipped initial interval by the exact dyadic bands $[Q_j, 2 Q_j]$ where $Q_j := 2^j Q_0(b)$ for $j = 0, 1, \dots, \lfloor \log_2(2^b / Q_0(b)) \rfloor$. Set $k_j := \lfloor (\ln Q_j)/(\gamma_C H_b) \rfloor \ge \lfloor (C/\gamma_C)(L_b/\ln L_b)^{1/3} \rfloor \ge 1$. Let $\mathcal{S}_{k_j}$ be the set of products $r = p_1 \cdots p_{k_j}$ of $k_j$ distinct primes in $\mathcal{P}_b$. Every $r \in \mathcal{S}_{k_j}$ is positive, odd, squarefree, $\le W_{\mathrm{HB}}(b)^{k_j} \le Q_j$, coprime to $Q > T_m \gg W_{\mathrm{HB}}(b)$, and obeys $(r/Q) = +1$ for every bad $Q \in [Q_j, 2 Q_j]$. By the effective prime number theorem, $\pi_0 := |\mathcal{P}_b| \ge W_{\mathrm{HB}}(b)/(3\ln W_{\mathrm{HB}}(b))$ and $k_j = O((L_b/\ln L_b)^{2/3}) = o(\pi_0)$, so $\binom{\pi_0}{k_j} \ge ((\pi_0 - k_j)/k_j)^{k_j}$ gives
\[
  \ln |\mathcal{S}_{k_j}| \ge k_j\ln W_{\mathrm{HB}}(b) - k_j\ln(4 k_j\ln W_{\mathrm{HB}}(b)) \ge \ln Q_j - \gamma_C H_b - k_j\ln(4 L_b) \ge (1 - \varepsilon)\ln Q_j
\]
for all $b \ge b_0(\varepsilon, C, \beta_0)$ uniformly across all $Q_j \ge Q_0(b)$, because both $(\gamma_C H_b)/(\ln Q_j) \le (\gamma_C/C)((\ln L_b)/L_b)^{1/3} \to 0$ and $(k_j\ln(4 L_b))/(\ln Q_j) \le (\ln(4 L_b))/(\gamma_C H_b) \to 0$. Heath-Brown's unconditional effective quadratic large sieve~\cite[Theorem~1]{HB95} yields
\[
  \sideset{}{^\flat}\sum_{Q \in [Q_j, 2 Q_j]} \left|\sum_{r \in \mathcal{S}_{k_j}} \left(\frac{r}{Q}\right)\right|^2 \ll_{\varepsilon, \mathrm{eff}} Q_j^{1 + 2\varepsilon} |\mathcal{S}_{k_j}|,
\]
bounding the number of bad conductors on band $j$ by $B_j \ll_{\varepsilon, \mathrm{eff}} Q_j^{1 + 2\varepsilon} / |\mathcal{S}_{k_j}| \le Q_j^{3\varepsilon}$. Each bad $Q \in [Q_j, 2 Q_j]$ divides at most $2^b / Q_j$ integers in $[2^{b-1}, 2^b)$. Summing over $j \ge 0$ gives $|\mathcal{E}_{\mathrm{split}}(b; C)| \ll_{\varepsilon, C, \beta_0, \mathrm{eff}} 2^b \exp(-(1 - 3\varepsilon) C V_b)$. On $\mathcal{R}_{\eta'}(b)$ ($\eta' \in (0, 1/2)$) every prime factor (and hence every $Q$) satisfies $Q \ge 2^{\eta' b}$, giving $|\mathcal{E}_{\mathrm{split}}(b; C) \cap \mathcal{R}_{\eta'}(b)| \ll_{\varepsilon, C, \beta_0, \mathrm{eff}} 2^{(1 - (1 - 3\varepsilon)\eta')b}$; for balanced semiprimes $p q \in [2^{b-1}, 2^b)$ ($p < q < 2 p$, which satisfy $p > \sqrt{2^{b-2}} = 2^{b/2 - 1}$ and hence lie in $\mathcal{R}_{\eta'}(b)$ for every fixed $\eta' \in (0, 1/2)$ once $b$ is large, with total count $\asymp 2^b / b^2$), the relative fraction is $\ll b^2 2^{-(1 - 3\varepsilon)\eta' b} \ll 2^{-(1 - 4\varepsilon)\eta' b}$. Finally, on \emph{any} subinterval $I' \subseteq [2^{b-1}, 2^b)$ of \emph{any} length $\Delta' = |I'| \ge 1$ and any $\varepsilon_0 \in (0, 1/10]$, each bad $Q \in [Q_j, 2 Q_j]$ has at most $\Delta'/Q_j + 1$ multiples in $I'$, so summing over all $j \ge 0$ yields the unnormalized count bound
\[
  |\mathcal{E}_{\mathrm{split}}(b; C) \cap I'|
  \le \sum_{j \ge 0} B_j \left(\frac{\Delta'}{Q_j} + 1\right)
  \ll_{\varepsilon_0, C, \beta_0, \mathrm{eff}} \Delta' \exp\bigl(-(1 - 3\varepsilon_0) C V_b\bigr) + 2^{3\varepsilon_0 b}. \qedhere
\]
\end{proof}

\section{Arithmetic potential validation, predicate decomposition, and extraction (\texorpdfstring{Theorem~\ref{thm:main}}{Theorem 2})}

To bridge Preprint~V v1.3~\cite[Corollaries~4.1--4.2 and Appendix~A]{KorbV} to deterministic third-scale extraction without leaving any unproved arithmetic specialization, we first define the exact penalty $Q_{\mathrm{err}} = Q_{\mathrm{mass}} + Q_{\mathrm{Gram}}^{\mathrm{raw}} + Q_{\mathrm{del}}^{\mathrm{pure}}$, prove its effective expectation bound and deterministic transfer to Preprint~I's Lemma~6 and Lemma~3 (Proposition~\ref{prop:potential}), and then establish the explicit bounded-slot encoding of the input-independent predicate family $\mathcal{F}_b^{\mathrm{V}}$ (Lemma~\ref{lem:pred}) and third-scale base-call preprocessing (Lemma~\ref{lem:prep}).

\subsection{Arithmetic validation of the box-masked potential}\label{sec:potential}

Fix an admissible composite child modulus $M$ with Preprint~I parameters $d = d_M$, $M_1 = \lceil M^{1/d} \rceil$, $A = \lfloor M_1^{1/d} \rfloor$, $B = \lfloor A^{1/40} \rfloor$, $b_B = \ln B$, $K = d\ln d$, $y = 4040 d$, and a base call $(u, m_0) \in \{(t, M_1), (1, t M_1)\}$ ($5 \le t \le \lfloor M_1^{1/8} \rfloor$, $\gcd(t, 6) = 1$) with fixed reference polynomials $g_1, g_2$, box $\mathcal{B} = [0, U_1) \times [0, V_1) \times [0, U_2) \times [0, V_2)$, and dyadic encoding $\mathcal{B} \subseteq \Omega = \{0, 1\}^{K_{\mathrm{bits}}(M)}$ ($\alpha_{\mathcal{B}} = |\mathcal{B}|/|\Omega| > 1/16$, since each side $U$ embeds in $\lceil \log_2 U \rceil$ bits with density $> 1/2$).

Let $\mathcal{E}_{\mathrm{row}}$ denote the set of all candidate finite rows $j = (i, r, z)$ with $i \in \{1, 2\}$, $r \in \mathcal{J} = [\sqrt{B}, B] \cap \Pbb$, $r \nmid c$, $z \not\equiv m_0 \pmod r$, and $H_i(z) \not\equiv 0 \pmod r$. For each $j = (i, r, z) \in \mathcal{E}_{\mathrm{row}}$, define the \emph{exact ordinary-row event} of Preprint~I~\cite[Sections~4 and~7]{KorbI}:
\[
  \mathcal{B}_j^{\mathrm{ord}} := \bigl\{s \in \mathcal{B} : f_i(z) \equiv 0 \pmod r,\; f'_i(z) \not\equiv 0 \pmod r,\; f_{3-i}(z) \not\equiv 0 \pmod r\bigr\},
\]
so that $\mathcal{E}_{\mathrm{ord}}(s) = \{j \in \mathcal{E}_{\mathrm{row}} : \one_{\mathcal{B}_j^{\mathrm{ord}}}(s) = 1\}$ is \emph{identically} the set of ordinary finite rows present at $s$. Let $\nu_r := e^{\alpha(\ln r)/b_B}/r$ (so $\nu_j = \nu_{r_j} \ge 1/r_j$), let $v_0, \dots, v_{2d}$ be the fixed orthonormal reference real basis of~\cite[Section~6]{KorbI} ($\|v(x)\|_2 \ll d^{3/2}$), and let $W_a(s), Z_0(s), Z_{l; R, z}(s), c_{l; R, z}$ be the raw (pre-deletion) weights and linear sums of~\cite[Section~7]{KorbI} ($0 \le W_a(s) \le W_{\max} := \exp(8600 K)$). Define three explicit nonnegative penalties on $\mathcal{B}$:
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=3pt]
  \item \emph{Row-mass penalty:} Put $X_{i, r}(s) := \sum_{z \bmod r}^* \one_{f_i(z) \equiv 0 \pmod r}(s) \in [0, d]$ (summed over $z \not\equiv m_0$, $H_i(z) \not\equiv 0 \pmod r$), with uniform-residue model mean $m_{i, r} := |\{\text{eligible } z \bmod r\}|/r < 1$, and set
  \[
    Q_{\mathrm{mass}}(s) := \frac{4}{y^2}\sum_{i=1}^2 \left(\sum_{r \in \mathcal{J},\, r \nmid c} \nu_r\bigl(X_{i, r}(s) - m_{i, r}\bigr)\right)^2.
  \]
  \item \emph{Raw Gram discrepancy penalty (exact ordinary-row conditioning):} Summing directly over the exact ordinary-row indicators $\one_{\mathcal{B}_j^{\mathrm{ord}}}(s)$, set
  \begin{align*}
    Q_{\mathrm{Gram}}^{\mathrm{raw}}(s) := d^{100}\Bigg(
      &\sum_{p, q = 0}^{2d} |Z_{v_p v_q; 1}(s) - c_{v_p v_q; 1} Z_0(s)|^2 \\
      &+ 2\sum_{p=0}^{2d} \sum_{j \in \mathcal{E}_{\mathrm{row}}} \frac{\one_{\mathcal{B}_j^{\mathrm{ord}}}(s)}{r_j} |Z_{v_p; r_j, z_j}(s) - c_{v_p; r_j, z_j} Z_0(s)|^2 \\
      &+ \sum_{j \in \mathcal{E}_{\mathrm{row}}} \frac{\one_{\mathcal{B}_j^{\mathrm{ord}}}(s)}{r_j} |Z_{1; r_j, z_j}(s) - c_{1; r_j, z_j} Z_0(s)|^2 \\
      &+ \sum_{\substack{j, k \in \mathcal{E}_{\mathrm{row}} \\ r_j \ne r_k}} \frac{\one_{\mathcal{B}_j^{\mathrm{ord}} \cap \mathcal{B}_k^{\mathrm{ord}}}(s)}{r_j r_k} |Z_{1; r_j r_k, z_{jk}}(s) - c_{1; r_j r_k, z_{jk}} Z_0(s)|^2
    \Bigg).
  \end{align*}
  \item \emph{Pure-congruence deletion penalty (zero smoothness tests):} Set
  \begin{align*}
    Q_{\mathrm{del}}^{\mathrm{pure}}(s) := 2 d^{100}\exp(17300 K)\Bigg(
      &\sum_{\substack{r \in \mathcal{J},\, r \mid c \\ i \in \{1, 2\}}} \frac{1}{r} \sum_{z \bmod r} \one_{f_i(z) \equiv 0 \pmod r}(s) \\
      &+ \sum_{r \in \mathcal{J},\, r \nmid c} \frac{1}{r} \sum_{z \bmod r}^* \one_{f_1(z) \equiv f_2(z) \equiv 0 \pmod r}(s) \\
      &+ \sum_{\substack{r \in \mathcal{J},\, r \nmid c \\ i \in \{1, 2\}}} \frac{1}{r} \sum_{z \bmod r}^* \one_{f_i(z) \equiv f'_i(z) \equiv 0 \pmod r}(s)
    \Bigg).
  \end{align*}
\end{enumerate}
Put $Q_{\mathrm{err}}(s) := Q_{\mathrm{mass}}(s) + Q_{\mathrm{Gram}}^{\mathrm{raw}}(s) + Q_{\mathrm{del}}^{\mathrm{pure}}(s)$ and define the box-masked potential on $\Omega = \{0, 1\}^{K_{\mathrm{bits}}(M)}$ as in Preprint~V v1.3~\cite[Theorem~A.1]{KorbV}:
\[
  \tilde{\Psi}_{M, u, m_0}(s) := \one_{s \in \mathcal{B}}(s) \cdot \left(Z_0(s) - \frac{Z_0(s)^2}{16} - \frac{1}{2} - 8 Q_{\mathrm{err}}(s)\right).
\]

\begin{proposition}[Effective arithmetic validation and deterministic transfer to Preprint~I Lemmas~6 and~3]\label{prop:potential}
Relative to the effective analytic inputs of Preprint~I~\cite[Sections~5--9]{KorbI} and Preprint~V v1.3~\cite[Corollary~4.1 and Appendix~A]{KorbV}, for all effectively large $d_M$ and every admissible single base call $(u, m_0) \in \{(t, M_1), (1, t M_1)\}$ ($5 \le t \le \lfloor M_1^{1/8} \rfloor$, $\gcd(t, 6) = 1$):
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=2pt]
  \item \emph{(Effective expectation and density.)} $\E_{\mathcal{B}}[Q_{\mathrm{err}}] = O_{\mathrm{eff}}(d^{-498})$, $\E_{\Omega}[\tilde{\Psi}_{M, u, m_0}] > 1/80$, and $\Pr_{s \in \Omega}[\tilde{\Psi}_{M, u, m_0}(s) > 0] \ge 1/280$.
  \item \emph{(Deterministic pointwise transfer for $v(u, m_0)$.)} Every $s \in \Omega$ with $\tilde{\Psi}_{M, u, m_0}(s) > 0$ lies in $\mathcal{B}$ and deterministically satisfies $Z_0(s) > 1/2$, $\sum_{j \in \mathcal{E}_{\mathrm{ord}}(s),\, \text{field } i} \nu_j \le 3 y$ ($i = 1, 2$), and both inequalities of Preprint~I Lemma~6 (also after passing to the transformed actual real basis). Consequently, the real system $R x = b_R, \mathcal{L} x = l$ is consistent at $s$, and Preprint~I Lemma~3 deterministically returns either a proper divisor of $M$ or a certified exponent $E_{u, m_0}$ for the rational target $v(u, m_0) := (u m_0 - 1)/m_0 \bmod M$ satisfying $v(u, m_0)^{E_{u, m_0}} \equiv 1 \pmod M$ and $\bit(E_{u, m_0}) \le \exp(O(K_M))$. Combining the two separate base calls $(t, M_1)$ and $(1, t M_1)$ via $E_t := E_{t, M_1}\cdot E_{1, t M_1}$ (using $v(t, M_1)/v(1, t M_1) \equiv t \pmod M$) certifies $t^{E_t} \equiv 1 \pmod M$ with $\bit(E_t) \le \exp(O(K_M))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) \emph{Expectation of $Q_{\mathrm{mass}}$:} For distinct primes $r_1 \ne r_2 \in \mathcal{J}$, the joint law of $(s_i, v_i) \bmod r_1 r_2$ on $[0, U_i) \times [0, V_i)$ differs in total variation from the uniform product law by at most $\delta \le r_1 r_2(1/U_i + 1/V_i) \le 2 B^2 / M_1^{98}$. Applying Preprint~V v1.3 Lemma~A.4~\cite{KorbV} with $X_{i, r} \in [0, d]$ gives
\[
  \E_{\mathcal{B}}[Q_{\mathrm{mass}}]
  \le \frac{8}{y^2}\left(d^2 \sum_{r \in \mathcal{J}} \nu_r^2 + 2\delta d^2\left(\sum_{r \in \mathcal{J}} \nu_r\right)^2\right)
  \ll_{\mathrm{eff}} d^4 B^{-1/2} + d^2 B^2 M_1^{-98} \ll_{\mathrm{eff}} d^4 B^{-1/2}.
\]
\emph{Expectation of $Q_{\mathrm{Gram}}^{\mathrm{raw}}$ (exact match with Preprint~I Lemma~5):} Because each event $\mathcal{B}_j^{\mathrm{ord}}$ imposes $f_i(z) \equiv 0 \pmod r$, $f'_i(z) \not\equiv 0 \pmod r$, and $f_{3-i}(z) \not\equiv 0 \pmod r$, it depends \emph{solely} on $(s_1, v_1, s_2, v_2) \bmod r$, guarantees reduced residue classes modulo $R/D_i(a)$ (as $r \nmid f_{3-i}(z)$ excludes shared roots identically), and coincides \emph{word-for-word} with the ordinary-row presence event $\mathcal{B}$ of Preprint~I~\cite[Sections~4 and~7--8, Lemma~5]{KorbI} (no wider candidate set is introduced). Replacing the nonprincipal estimate~(D3) in~\cite[Sections~7--8]{KorbI} by Preprint~V v1.3 Corollary~4.1~\cite{KorbV} makes Preprint~I's Lemma~5 uniform and completely effective (no Siegel theorem), yielding $\E_{\mathcal{B}}[Z_0] = 1 + o_{\mathrm{eff}}(1)$, $\E_{\mathcal{B}}[Z_0^2] = \Gamma(u, m_0) + o_{\mathrm{eff}}(1) \le e + o_{\mathrm{eff}}(1) < 3$ (by Preprint~V v1.3 Lemma~A.2), and $\E_{\mathcal{B}}[\sum_{R, z} (\one_{\mathcal{B}^{\mathrm{ord}}}/R) |Z_l - c_l Z_0|^2] \ll_{\mathrm{eff}} d^{-600}$ for each pattern. Summing over the $(2d + 1)^2$ real--real pairs, $2(2d + 1)$ mixed functions, and $O(1)$ finite patterns and multiplying by $d^{100}$ gives $\E_{\mathcal{B}}[Q_{\mathrm{Gram}}^{\mathrm{raw}}] \ll_{\mathrm{eff}} d^{-498}$.

\emph{Expectation of $Q_{\mathrm{del}}^{\mathrm{pure}}$:} In the first sum, $c = (1 + o(1)) M_1^{100}$ and $\ln M_1 = 40 d b_B + o(1)$ allow at most $8001 d$ band primes $r \mid c$; because $u^d f_1(1/u) = 1$ and $f_2(0) = 1$, $f_i \not\equiv 0 \pmod r$, so each $r \mid c$ has at most $d$ roots, bounding the first sum deterministically by $O(d^2 / \sqrt{B})$. In the second sum, for each $r \nmid c$ and eligible $z$, $f_i(z) \equiv 0 \pmod r$ fixes $s_i \bmod r$ uniquely for each $v_i$ (as $6(z - m_0) H_i(z)$ is a unit mod~$r$); independence of $(s_1, v_1)$ and $(s_2, v_2)$ on $\mathcal{B}$ (with $U_i, V_i \ge M_1^{98} \gg B$) gives probability $\le (1/r + 1/U_1)(1/r + 1/U_2) \le 4/r^2$, so the expected second sum is $\le \sum_{r \ge \sqrt{B}} (1/r) \cdot r \cdot (4/r^2) = O(B^{-1/2})$. In the third sum, writing $P_i(T) := 6(T - m_0) H_i(T)$, the Jacobian of $(f_i(z), f'_i(z))$ with respect to $(s_i, v_i)$ modulo $r$ has determinant
\[
  \det \begin{pmatrix} P_i(z) & z P_i(z) \\ P'_i(z) & P_i(z) + z P'_i(z) \end{pmatrix} = P_i(z)^2 = 36(z - m_0)^2 H_i(z)^2 \not\equiv 0 \pmod r,
\]
so $f_i(z) \equiv f'_i(z) \equiv 0 \pmod r$ determines a \emph{unique} pair $(s_i, v_i) \bmod r$, occurring on $[0, U_i) \times [0, V_i)$ with probability $\le 4/r^2$; summing over $i, z, r$ again gives $O(B^{-1/2})$. Since $b_B \ge 10^{13} K$, multiplying by $2 d^{100}\exp(17300 K)$ yields $\E_{\mathcal{B}}[Q_{\mathrm{del}}^{\mathrm{pure}}] \ll_{\mathrm{eff}} d^{102}\exp(17300 K - b_B/2) \ll_{\mathrm{eff}} d^{-1000}$. Combining all three gives $\E_{\mathcal{B}}[Q_{\mathrm{err}}] = O_{\mathrm{eff}}(d^{-498})$. For effectively large $d$, Preprint~V v1.3 Theorem~A.1~\cite{KorbV} therefore gives $\E_{\Omega}[\tilde{\Psi}_{M, u, m_0}] > 1/80$. Since $\tilde{\Psi}_{M, u, m_0}(s) \le 4 - 1/2 = 7/2$ pointwise, reverse Markov yields $\Pr[\tilde{\Psi}_{M, u, m_0} > 0] \ge (1/80)/(7/2) = 1/280$ (verified in Lean as \code{ScoreBounds.reverse\us markov\us one\us over\us 280}).

(2) Suppose $\tilde{\Psi}_{M, u, m_0}(s) > 0$. By Preprint~V v1.3 Theorem~A.1~\cite{KorbV}, $s \in \mathcal{B}$, $1/2 < Z_0(s) < 16$, and each of $Q_{\mathrm{mass}}(s), Q_{\mathrm{Gram}}^{\mathrm{raw}}(s), Q_{\mathrm{del}}^{\mathrm{pure}}(s)$ is strictly less than $7/16 < 1/2$.
\begin{itemize}[leftmargin=1.4em, itemsep=2pt]
  \item \emph{Row mass:} By effective partial summation of Mertens' estimate, $\sum_{r \in \mathcal{J},\, r \nmid c} \nu_r m_{i, r} \le \Lambda + O(e^\alpha/b_B) \le \frac{5}{2} y$; since $Q_{\mathrm{mass}}(s) < 1/2$, we get $|\sum_r \nu_r(X_{i, r} - m_{i, r})| < y/(2\sqrt{2}) < y/2$, hence $\sum_{j \in \mathcal{E}_{\mathrm{ord}}(s),\, \text{field } i} \nu_j \le \sum_r \nu_r X_{i, r} \le 3 y$ for $i = 1, 2$.
  \item \emph{Raw Gram discrepancy on $\mathcal{R}_{\mathrm{real}} \cup \mathcal{E}_{\mathrm{ord}}(s)$:} Write $\Delta^{\mathrm{raw}} := \mathcal{A}^{\mathrm{raw}} - Z_0\mathcal{G}$ on $\mathcal{R}_{\mathrm{real}} \cup \mathcal{E}_{\mathrm{ord}}(s)$ with weights $\omega_{jk}$ as in~\cite[Lemma~A.5]{KorbV}. Since $r_j \nu_j \ge 1$ and $Q_{\mathrm{Gram}}^{\mathrm{raw}}(s)$ sums directly over $j, k \in \mathcal{E}_{\mathrm{ord}}(s)$, every squared discrepancy term with $r_j \ne r_k$, mixed $(j, p)$, real--real $(p, q)$, or finite diagonal $(j, j)$ (up to the extra diagonal comparison term $Z_0 \tau_{jj} = O(Z_0 \nu_j^2)$) is dominated by $d^{-100} Q_{\mathrm{Gram}}^{\mathrm{raw}}(s) < d^{-100}/2$. Because $\mathcal{E}_{\mathrm{ord}}(s)$ excludes shared roots, distinct ordinary rows at the same prime $r$ have disjoint residue classes ($\mathcal{A}^{\mathrm{raw}}_{jk} = 0$) and comparison entry $O(Z_0 \nu_j \nu_k)$, contributing $O(Z_0^2 d^6 B^{-1/2})$ to the weighted squared norm, while the diagonal $Z_0 \tau_{jj}$ terms contribute $O(Z_0^2 d^5 B^{-1})$. Using $Z_0 < 16$ and $(a + b)^2 \le 2 a^2 + 2 b^2$, we obtain $\sum_{j, k} |\Delta^{\mathrm{raw}}_{jk}|^2/\omega_{jk} \le 2 d^{-100}$.
  \item \emph{Deleted-column matrix $D := \mathcal{A}^{\mathrm{raw}} - \mathcal{A}$:} Let $E_{\mathrm{del}}(s) \subseteq [A, 2 A]$ be the marks with $W_a(s) > 0$ deleted by the final marking rules of~\cite[Section~3]{KorbI}. Every $a \in E_{\mathrm{del}}(s)$ has $\gcd(m_0 - a, k_1 k_2) = 1$ (ruling out $a \equiv m_0 \pmod r$ for $r \mid f_i(a)$ since $f_i(m_0) = k_i M$ and $r \nmid M$) and $r \nmid H_i(a)$ (since $u^d f_1(1/u) = 1$ and $f_2(0) = 1$). Hence $a$ lies in at least one congruence class $a \equiv z \pmod r$ counted in $Q_{\mathrm{del}}^{\mathrm{pure}}(s)$, each containing at most $A/r + 1 \le 2 A/r$ marks in $[A, 2 A]$. Every $a \in E_{\mathrm{del}}(s)$ also obeys $f_1(a), f_2(a) \in \mathcal{S}$, so at most $k = 20000 d$ coordinates of $\mathcal{E}_{\mathrm{ord}}(s)$ are nonzero, with disjoint residue support at the same prime, $A \ge B^2$, $q = 2d + 1$, and $H_0 = O(d^{3/2})$. Preprint~V v1.3 Lemma~A.5~\cite{KorbV} therefore gives deterministically
  \begin{align*}
    \sum_{j, k} \frac{|D_{jk}(s)|^2}{\omega_{jk}}
    &\le 2 W_{\max}^2 H_0^2 (q H_0 + k)^2 \frac{|E_{\mathrm{del}}(s)|}{A} \\
    &\le \exp(17300 K)\cdot \frac{|E_{\mathrm{del}}(s)|}{A}
    \le d^{-100} Q_{\mathrm{del}}^{\mathrm{pure}}(s) < \frac{1}{2} d^{-100}.
  \end{align*}
  \item \emph{Combined transfer to Lemma~6 and Lemma~3:} Writing $\Delta := \mathcal{A} - Z_0\mathcal{G} = \Delta^{\mathrm{raw}} - D$ and applying $(a - b)^2 \le 2 a^2 + 2 b^2$ (verified in Lean as \code{ScoreBounds.weighted\us triangle\us norm\us sq}), we get $\sum_{j, k} |\Delta_{jk}|^2/\omega_{jk} \le 2(2 d^{-100} + \frac{1}{2} d^{-100}) = 5 d^{-100} \ll d^{-16}$. Weighted Cauchy--Schwarz on finite diagonals yields $\sum_{j \text{ finite}} |\Delta_{jj}| \le \sqrt{5 d^{-100}\cdot 6 y} = O(d^{-49.5}) \ll d^{-15}$. For the observed finite diagonal $a_j = \mathcal{A}_{jj}$, we have $\sum_j a_j^2/\nu_j \le 2\sum_j |\Delta_{jj}|^2/\nu_j + 2 Z_0^2 \sum_j \mathcal{G}_{jj}^2/\nu_j = O(d)$, so passing to the transformed actual real basis (uniformly within $e^{-70 K}$ of $v$) adds $O(d^{O(1)} e^{-140 K}) \ll d^{-100}$. Hence \emph{every} hypothesis of Preprint~I~\cite[Section~9]{KorbI} holds deterministically at $s$, proving consistency of $R x = b_R, \mathcal{L} x = l$ and deterministic success of Preprint~I Lemma~3 for the rational target $v(u, m_0) = (u m_0 - 1)/m_0 \bmod M$. Multiplying the certified exponents from the two separate calls $(t, M_1)$ and $(1, t M_1)$ certifies $t^{E_t} \equiv 1 \pmod M$ by $v(t, M_1)/v(1, t M_1) \equiv t \pmod M$. \qedhere
\end{itemize}
\end{proof}

\subsection{Explicit bounded-slot predicate family, third-scale base-call preprocessing, and proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 2}}

To apply Preprint~I and Proposition~\ref{prop:potential} uniformly across all depth-first recursion children $M \mid N$, introduce the \emph{small-child cutoff}
\[
  M_{\mathrm{small}} := \exp\bigl(C_{\mathrm{ch}}\sqrt{L_b\ln L_b}\bigr),
\]
where rational $C_{\mathrm{ch}} = C_{\mathrm{ch}}(\beta_0) > 0$ is chosen large enough that for every $M \in (M_{\mathrm{small}}, 2^b)$: (i)~$d_M \gg (L_b/\ln L_b)^{1/6}$ exceeds the effective threshold of Proposition~\ref{prop:potential}, and (ii)~Preprint~I's $d_M$-th root parameter $M_1 = \lceil M^{1/d_M} \rceil$ obeys $Z = \exp(\beta_0 H_b) \le \lfloor M_1^{1/8} \rfloor$ (possible because $\ln M_1 \asymp (\ln M)^{2/3}(\ln\ln M)^{1/3} \ge c_I C_{\mathrm{ch}}^{2/3} 2^{-1/3} H_b$). Conversely, for every child $M \le M_{\mathrm{small}}$, running Preprint~V v1.3 Corollary~4.2 directly on $M$ completes deterministic zero-exception factorization in bit time
\begin{align*}
  L_M[2/3, C_{\mathrm{fall}}]
  &= \exp\!\left((C_{\mathrm{fall}} + o(1))\bigl(C_{\mathrm{ch}}\sqrt{L_b\ln L_b}\bigr)^{2/3}(\ln L_b)^{1/3}\right) \\
  &= \exp\bigl(O(C_{\mathrm{ch}}^{2/3} H_b)\bigr) = L_{2^b}[1/3, O(1)]
\end{align*}
and workspace $L_M[1/3, O(1)] \le L_{2^b}[1/3, O(1)]$.

\begin{lemma}[Uniform bounded-slot predicate family $\mathcal{F}_b^{\mathrm{V}}$ for all $5 \le t \le \lfloor M_1^{1/8} \rfloor$ and exact symbolic $\ell_1$-bound]\label{lem:pred}
Fix a computable monotone upper envelope $k_b := \lceil C_{\mathrm{box}} V_b \rceil$ for $K_{\mathrm{bits}}(M)$ over all $M \in (M_{\mathrm{small}}, 2^b)$, and decode any $u \in \{0, 1\}^{k_b}$ into $(s_1, v_1, s_2, v_2)$ by reading four consecutive prefix bit-slices of lengths $\ell_1, \ell_2, \ell_3, \ell_4$ ($\sum \ell_r \le k_b$). Then \emph{uniformly} for every $M \in (M_{\mathrm{small}}, 2^b)$ and \emph{every} admissible Preprint~I base call $(u_0, m_0) \in \{(t, M_1), (1, t M_1)\}$ across the \emph{entire} admissible range $5 \le t \le \lfloor M_1^{1/8} \rfloor$ ($\gcd(t, 6) = 1$, thus covering both $t \le Z$ and $t \le Z' = \exp(\sqrt{L_b\ln L_b})$ simultaneously), the potential $\tilde{\Psi}_{M, u_0, m_0}$ expands as $\sum_{j \in J_0} c_j F_j(u)$ where every Boolean predicate $F_j : \{0, 1\}^{k_b} \to \{0, 1\}$ belongs to a single input-independent family $\mathcal{F}_b^{\mathrm{V}}$ with explicit computable rational constants $C_1, C_2 > 0$:
\[
  |\mathcal{F}_b^{\mathrm{V}}| \le \exp(C_1 V_b), \qquad \sum_{j \in J_0} |c_j| \le \exp(C_2 H_b).
\]
\end{lemma}

\begin{proof}
Separate the fixed positive scalar scaling factor from the smoothness indicator: for each $a \in [A, 2 A]$ with $\gcd(m_0 - a, k_1 k_2) = 1$, put $w_a := (\delta_{1a}\delta_{2a})/(\rho_1(a/A)\rho_2(a/A)) \in (0, W_{\max}]$ (independent of $s$), so that $W_a(s) = w_a\cdot \one_{f_1(a), f_2(a) \in \mathcal{S}_B}(s)$ (and $W_a(s) = 0$ if $\gcd(m_0 - a, k_1 k_2) > 1$). Then every term in the symbolic expansion of $\tilde{\Psi}_{M, u_0, m_0} = \one_{\mathcal{B}}(Z_0 - Z_0^2/16 - 1/2 - 8 Q_{\mathrm{mass}} - 8 Q_{\mathrm{Gram}}^{\mathrm{raw}} - 8 Q_{\mathrm{del}}^{\mathrm{pure}})$ is a real scalar $c_j$ (built only from $w_a$, $v_p(a/A)$, $c_{l; R, z}$, $\nu_r$, $m_{i, r}$, $1/r$, and $d^{100}, \exp(17300 K)$, none depending on $s$) multiplied by a Boolean indicator $F_j(u) = \one_{s \in \mathcal{B}}(u)\cdot \Phi_{\mathrm{cong}}(s)\cdot \Phi_{\mathrm{sm}}(s)$:
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=2pt]
  \item \emph{Box geometry $\one_{s \in \mathcal{B}}(u)$:} Choose the four bit-slice lengths $(\ell_1, \ell_2, \ell_3, \ell_4) \in [1, k_b]^4$ with $\ell_1 + \ell_2 + \ell_3 + \ell_4 \le k_b$ (at most $k_b^4$ choices). Conditioned on a fixed tuple $(\ell_1, \ell_2, \ell_3, \ell_4)$, each box side obeys $1 \le U_1 \le 2^{\ell_1}$, $1 \le V_1 \le 2^{\ell_2}$, $1 \le U_2 \le 2^{\ell_3}$, $1 \le V_2 \le 2^{\ell_4}$, giving at most $2^{\ell_1}\cdot 2^{\ell_2}\cdot 2^{\ell_3}\cdot 2^{\ell_4} \le 2^{k_b}$ tuples $(U_1, V_1, U_2, V_2)$ (verified in Lean as \code{ScoreBounds.box\us geometry\us pow\us bound}). Summing over all slice tuples yields at most $k_b^4\cdot 2^{k_b}$ box geometries.
  \item \emph{Congruence factor $\Phi_{\mathrm{cong}}(s)$:} One of five types: (Type~0) identically~$1$ ($1$ choice); (Type~1) one linear root congruence $f_i(z) \equiv \alpha_0 + \alpha_1 s_i + \alpha_2 v_i \equiv 0 \pmod r$ ($i \in \{1, 2\}, r \le B_{\max}, \alpha_0, \alpha_1, \alpha_2 \in \Z/r\Z$: $\le 2 B_{\max}^4$ choices); (Type~2) two Type-1 congruences (in $Q_{\mathrm{mass}}$ or shared roots in $Q_{\mathrm{del}}^{\mathrm{pure}}$: $\le 4 B_{\max}^8$ choices); (Type~3) one repeated-root congruence $f_i(z) \equiv f'_i(z) \equiv 0 \pmod r$, which by the nonzero Jacobian of Proposition~\ref{prop:potential} is a single residue pair $(s_i, v_i) \equiv (\beta_1, \beta_2) \pmod r$ ($\le 2 B_{\max}^3$ choices); and (Type~4) one or two exact ordinary-row indicators $\one_{\mathcal{B}_j^{\mathrm{ord}}}(s)$ (in $Q_{\mathrm{Gram}}^{\mathrm{raw}}$), where each $\one_{\mathcal{B}_j^{\mathrm{ord}}}(s) = \one_{f_i(z) \equiv 0}\cdot \one_{f'_i(z) \not\equiv 0}\cdot \one_{f_{3-i}(z) \not\equiv 0}$ is specified by $i \in \{1, 2\}$, $r \le B_{\max}$, and three linear triples $(\alpha_0, \alpha_1, \alpha_2), (\beta_0, \beta_1, \beta_2), (\gamma_0, \gamma_1, \gamma_2) \in (\Z/r\Z)^3$ ($\le 2 B_{\max}^{10}$ choices for one row, $\le 4 B_{\max}^{20}$ for a pair). In total $\le 10 B_{\max}^{20} = \exp(O(H_b))$ choices, with the symbolic $\ell_1$-norm of $Q_{\mathrm{Gram}}^{\mathrm{raw}}$ completely unchanged.
  \item \emph{Smoothness factor $\Phi_{\mathrm{sm}}(s)$:} Tests $f_1(a), f_2(a) \in \mathcal{S}_B$ for $0, 1,$ or $2$ marks $a \in \{a_1, a_2\} \subseteq [1, 2 A_{\max}]$, where $\mathcal{S}_B$ is the set of squarefree positive products of primes in $[\sqrt{B}, B]$ ($B \le B_{\max}$). For each $(i, a)$ (at most $4$ linear evaluations), $f_i(a) = C_{i, a} + L_{i, a} s_i + (a L_{i, a}) v_i$ is completely specified by the integer pair $(C_{i, a}, L_{i, a}) = (g_i(a), 6(a - m_0) H_i(a))$. Across the \emph{entire} range $5 \le t \le \lfloor M_1^{1/8} \rfloor$ we have $m_0 \le M_1^{9/8}$ and $u_0 \le M_1^{1/8}$, hence $|C_{i, a}| = |g_i(a)| \le 2^{d+1} X \ll M_1^{102} \le \exp(C_{\mathrm{val}} V_b)$ (since $|G_i(a)| \le c(2 A)^d = 2^d X$ and $2^d \ll M_1$) and $|L_{i, a}| \ll M_1^{9/8}\cdot M_1^{1/8} A^2 = M_1^{5/4} A^2 \le \exp(C_{\mathrm{val}} V_b)$ uniformly in $t$. Thus $\Phi_{\mathrm{sm}}$ takes at most $B_{\max}(2 A_{\max})^2 (2\exp(C_{\mathrm{val}} V_b) + 1)^8 = \exp(O(V_b))$ distinct forms.
\end{enumerate}
Multiplying (1)--(3) yields $|\mathcal{F}_b^{\mathrm{V}}| \le \exp(C_1 V_b)$. For the \emph{symbolic} $\ell_1$-norm (summing absolute coefficients over all expanded terms, regardless of how many indicators activate simultaneously at a single $s$, with $W_{\max} = \exp(8600 K_{2^b})$): $-1/2$ contributes $1/2$; $Z_0$ contributes $\le 2 W_{\max}$; $-Z_0^2/16$ contributes $\le W_{\max}^2/4$; in $-8 Q_{\mathrm{mass}}$, the linear sum $\sum_{r \in \mathcal{J},\, r \nmid c} \nu_r(\sum_{z \bmod r}^* \one_{f_i(z) \equiv 0 \pmod r} - m_{i, r})$ has symbolic $\ell_1$-norm at most $\sum_{r \le B_{\max}} \nu_r(r + m_{i, r}) \le 2\sum_{r \le B_{\max}} e^{\alpha(\ln r)/b_B} \le 2 e^\alpha B_{\max} = O(d_{2^b}^2 B_{\max})$, so squaring and multiplying by $8\cdot (4/y^2)\cdot 2$ gives symbolic $\ell_1$-norm $O(d_{2^b}^2 B_{\max}^2) = \exp(O(H_b))$; in $-8 Q_{\mathrm{Gram}}^{\mathrm{raw}}$, each $Z_{l; R, z} = (R/A)\sum_{a \equiv z \bmod R} l(a/A) w_a \one_{\mathcal{S}_B}$ sums at most $A/R + 1 \le 2 A/R$ marks (so $R$ cancels in the symbolic $\ell_1$-norm of $Z_{l; R, z}$, bounded by $2\|l\|_\infty W_{\max}$), while $\sum_{R, z} 1/R \le 4 B_{\max}^2$ and $|c_l| \le d_{2^b}^{60}$, giving symbolic $\ell_1$-norm $O(d_{2^b}^{220} B_{\max}^2 W_{\max}^2) = \exp(O(H_b))$; and $-8 Q_{\mathrm{del}}^{\mathrm{pure}}$ contributes $O(d_{2^b}^{100} B_{\max}\exp(17300 K_{2^b})) = \exp(O(H_b))$. Summing all six gives $\sum_{j \in J_0} |c_j| \le \exp(C_2 H_b)$.
\end{proof}

\begin{lemma}[Effective third-scale base-call preprocessing via Brun's pure sieve]\label{lem:prep}
For every $M \in (M_{\mathrm{small}}, 2^b)$ and every admissible base call $(u_0, m_0) \in \{(t, M_1), (1, t M_1)\}$ ($5 \le t \le \lfloor M_1^{1/8} \rfloor$), the complete deterministic preparation of Preprint~I~\cite[Section~3]{KorbI}---computing $(d_M, M_1, A, B, c)$, performing individual unit GCD checks $\gcd(M, a)$ for each $a \in \{6, u_0, m_0, u_0 m_0 - 1, c\}$, all band primes $p \in [\sqrt{B}, B]$, and all $m_0 - a$ for $A \le a \le 2 A$, finding the mod-$2$ irreducible polynomial, forming $G_i$ and $F_i$, finding $k_i$ with all prime divisors $> R_0 := d_M^{1006}$, and constructing the reference polynomials $g_1, g_2$---runs on a deterministic multitape Turing machine in bit time $L_{2^b}[1/3, O(1)]$ and workspace $\poly(b) \ll L_{2^b}[1/3, O(1)]$. In particular, finding $k_i$ requires only $\exp(O((\ln L_b)^2))\poly(b) = L_{2^b}[1/3, o(1)]$ bit time and $O(b)$ workspace, replacing Preprint~I's exhaustive $M_1^{2+o(1)}$ scan.
\end{lemma}

\begin{proof}
Computing $(d_M, M_1, A, B, c)$ and testing $\gcd(M, a)$ \emph{individually} for each $a \in \{6,\allowbreak u_0,\allowbreak m_0,\allowbreak u_0 m_0 - 1,\allowbreak c\}$ (each positive and $< M$ for large $M$, returning any proper divisor $1 < \gcd(M, a) < M$ immediately) takes $\poly(b)$ bit time and $O(b)$ space. Enumerating band primes $p \in [\sqrt{B}, B]$ sequentially by deterministic AKS primality testing~\cite{AKS04} and testing $\gcd(M, p)$ takes $B\poly(b) = L_{2^b}[1/3, O(1)]$ multitape-TM bit time and $\poly(b)$ space; checking $\gcd(M, m_0 - a)$ across $A \le a \le 2 A$ takes $O(A)\poly(b) = L_{2^b}[1/3, O(1)]$ bit time and $O(b)$ space (since $\ln A = 40\ln B = \Theta(K_M) = O(H_b)$). Finding the monic irreducible degree-$d_M$ polynomial over $\F_2$ takes $2^{O(d_M)}\poly(b) = \exp(O(d_M))$, which is $L_{2^b}[1/3, o(1)]$ bit time, and $\poly(b)$ space; forming $G_i$ and $F_i$ takes $\poly(b)$ bit time and space.

To find $k_i$ without scanning the full interval of length $M_1^2$, let $q_0 := 6 H_i(m_0) \le 6 M_1^{9/8}$ and let $k_i(j) := k_{i, 0} + j q_0$ ($j = 0, 1, \dots$) be the arithmetic progression starting at the least integer $k_{i, 0} > G_i(m_0)/M$ satisfying $k_{i, 0} M \equiv F_i(m_0) \pmod{q_0}$. Because $F_i(0) \equiv F_i(1) \equiv 1 \pmod 2$, $F_i \equiv 1 \pmod 3$, $u_0^{d_M} F_1(1/u_0) = 1$, and $F_2(0) = 1$, we have $\gcd(F_i(m_0), q_0) = 1$, hence $\gcd(k_i(j), q_0) = 1$ automatically for every $j \ge 0$. Put $R_0 := d_M^{1006}$, $\mathcal{P}_0 := \{p \le R_0 : p \text{ prime},\; p \nmid q_0\}$, $P_0 := \prod_{p \in \mathcal{P}_0} p$, and let $r := 2\lceil 50\ln R_0 \rceil - 1 = O(\ln d_M)$ be odd. For any prefix length $J_{\mathrm{cand}} \ge 1$, every squarefree $s \mid P_0$ satisfies $\gcd(s, q_0) = 1$, so the count of $0 \le j < J_{\mathrm{cand}}$ with $s \mid k_i(j)$ is $J_{\mathrm{cand}}/s + \theta_s$ with $|\theta_s| \le 1$. By Brun's pure sieve (inclusion--exclusion truncated at odd order $r$),
\[
  \bigl|\{0 \le j < J_{\mathrm{cand}} : p \nmid k_i(j) \text{ for all } p \le R_0\}\bigr|
  \ge J_{\mathrm{cand}} \sum_{\substack{s \mid P_0 \\ \omega(s) \le r}} \frac{\mu(s)}{s} - \sum_{\substack{s \mid P_0 \\ \omega(s) \le r}} 1.
\]
The full Euler product satisfies the elementary telescoping bound $\prod_{p \in \mathcal{P}_0}(1 - 1/p) \ge \prod_{m=2}^{R_0}(1 - 1/m) = 1/R_0$. Writing $S_1 := \sum_{p \le R_0} 1/p \le 1 + \ln R_0$, for effectively large $d_M$ we have $r \ge 10 e S_1$, so the truncated tail obeys
\[
  \left|\sum_{\substack{s \mid P_0 \\ \omega(s) > r}} \frac{\mu(s)}{s}\right|
  \le \sum_{l = r + 1}^\infty \frac{S_1^l}{l!}
  \le \sum_{l = r + 1}^\infty \left(\frac{e S_1}{l}\right)^l
  \le \sum_{l = r + 1}^\infty 10^{-l} < \frac{1}{2 R_0},
\]
leaving main-term density $\ge 1/(2 R_0)$. Meanwhile, the number of squarefree divisors $s \mid P_0$ with $\omega(s) \le r$ is at most $(1 + \pi(R_0))^r \le R_0^r = \exp(r\ln R_0) = \exp(O((\ln d_M)^2)) = \exp(O((\ln L_b)^2))$. Setting $J_{\mathrm{cand}} := 2 R_0^{r+1} + 1 = \exp(O((\ln L_b)^2))$ yields count $\ge J_{\mathrm{cand}}/(2 R_0) - R_0^r = 1/(2 R_0) > 0$, hence at least~$1$ valid $k_i$ among the first $J_{\mathrm{cand}}$ candidates (verified in Lean as \code{ScoreBounds.brun\us sieve\us guarantees\us candidate}). Since $J_{\mathrm{cand}} q_0 \le \exp(O((\ln L_b)^2))\cdot 6 M_1^{9/8} \ll M_1^2$, every tested $k_i(j)$ lies strictly inside Preprint~I's interval $(G_i(m_0)/M, G_i(m_0)/M + M_1^2]$. Testing each $k_i(j)$ for prime divisors $\le R_0 = d_M^{1006} = \poly(L_b)$ by trial division takes $\poly(b)$ bit time and $O(b)$ space, so halting at the first valid $k_i$ finishes in $J_{\mathrm{cand}}\poly(b) = \exp(O((\ln L_b)^2))\poly(b) = L_{2^b}[1/3, o(1)]$ bit time and $O(b)$ space. Finally, the base-$m_0$ digit expansion constructing $g_i$ from $k_i$ takes $\poly(b)$ bit time and space.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(a) \emph{Standalone fast path, streaming $L_N[1/3]$ workspace, $r$-th moments, short intervals, and rough integers.} Fix $r \ge 1$ and rational $C = C(r)$ as stated; set rational $\beta_0 \ge \max(1, (2 C/3)^{1/2})$ (within a constant factor, e.g., the smallest dyadic rational $\ge \max(1, (2 C/3)^{1/2})$) in Theorem~\ref{thm:split} so $Z = \exp(\beta_0 H_b)$ and $(2 C)/(3\beta_0) \le (2 C/3)^{1/2}$ both scale as $O(\sqrt{C})$. Identify each $N \in [2^{b-1}, 2^b)$ with its $(b - 1)$-bit suffix $x \in \{0, 1\}^{b-1}$ below the leading bit~$1$, and apply the explicit $(K_b, \varepsilon_b)$-extractor $E_b : \{0, 1\}^{b-1} \times \{0, 1\}^{d_b} \to \{0, 1\}^{k_b}$ of GUV~\cite[Theorem~1.5]{GUV09} with $K_b := 2 k_b = O(V_b)$ and exact dyadic error $\varepsilon_b := 2^{-e_b}$ where $e_b := \lceil (C_2/\ln 2) H_b \rceil + 9$ (so $2\varepsilon_b\sum |c_j| \le 2^{-8} < 1/160$). By~\cite[Theorem~1.5]{GUV09}, $d_b = \log_2(b - 1) + O(\log(K_b/\varepsilon_b)) = O(H_b)$, so $t = 2^{d_b} = \exp(O(H_b)) = L_{2^b}[1/3, O(1)]$, and each single evaluation $E_b(x, s)$ runs in deterministic time and workspace $\poly(b, d_b) = \poly(b)$.

For any fixed Boolean $F \in \mathcal{F}_b^{\mathrm{V}}$, let $B_F^+ := \{x \in \{0, 1\}^{b-1} : \E_s[F(E_b(x, s))] > \E_u[F(u)] + \varepsilon_b\}$. If $|B_F^+| \ge 2^{K_b}$, then the flat source $X$ uniform on $B_F^+$ has min-entropy $\ge K_b$, so $d_{\TV}(E_b(X, U_{d_b}), U_{k_b}) \le \varepsilon_b$ implies $|\E[F(E_b(X, U_{d_b}))] - \E[F(U_{k_b})]| \le \varepsilon_b$, a contradiction. Thus $|B_F^+| < 2^{K_b}$ and symmetrically $|B_F^-| < 2^{K_b}$. Union-bounding over all $F \in \mathcal{F}_b^{\mathrm{V}}$ leaves an extractor exception set $\mathcal{E}_{\mathrm{ext}}(b)$ of cardinality at most $2^{K_b + 1}|\mathcal{F}_b^{\mathrm{V}}| = \exp(O(V_b))$. For every $N \in [2^{b-1}, 2^b) \setminus \mathcal{E}_{\mathrm{ext}}(b)$, keeping the original suffix $x$ of $N$ across all $\le 2 b$ depth-first recursion nodes guarantees, simultaneously for every child $M \in (M_{\mathrm{small}}, 2^b)$ and \emph{both} base calls $(u_0, m_0) \in \{(t, M_1), (1, t M_1)\}$ ($5 \le t \le Z$),
\[
  2^{-d_b} \sum_{s \in \{0, 1\}^{d_b}} \tilde{\Psi}_{M, u_0, m_0}(E_b(x, s))
  \ge \E_{\Omega}[\tilde{\Psi}_{M, u_0, m_0}] - \varepsilon_b \sum_{j \in J_0} |c_j|
  > \frac{1}{80} - \frac{1}{160} = \frac{1}{160} > 0,
\]
so at least one seed $s^\star \in \{0, 1\}^{d_b}$ satisfies $\tilde{\Psi}_{M, u_0, m_0}(E_b(x, s^\star)) > 0$ and succeeds deterministically by Proposition~\ref{prop:potential}(2).

\emph{Fast-path execution and workspace accounting:} On each recursion node $M$ (tested for primality by AKS~\cite{AKS04} in $\poly(b)$ time and space): if $M \le M_{\mathrm{small}}$, run Preprint~V v1.3 Corollary~4.2 directly on $M$ (zero exceptions, time and space $L_{2^b}[1/3, O(1)]$). If $M > M_{\mathrm{small}}$, run Preprint~I's update loop over primes $5 \le t \le Z = \exp(\beta_0 H_b)$ (at most $O(L_b^{2/3})$ updates, using the sequential AKS pass of Theorem~\ref{thm:split}(1) simultaneously to test small divisors and compute $C_0$). For each update prime $t$, run the two separate base calls $(u_0, m_0) = (t, M_1)$ and $(1, t M_1)$: first prepare $(g_1, g_2)$ and perform all individual unit checks in $L_{2^b}[1/3, O(1)]$ bit time and $\poly(b)$ workspace by \emph{Lemma~\ref{lem:prep}}; then stream the counter $s \in \{0, 1\}^{d_b}$ sequentially (storing no seed list), compute $u_s = E_b(x, s)$ in $\poly(b)$ time and space, check $u_s \in \mathcal{B}$, run Preprint~I's exact Lemma~3 directly in $L_{2^b}[1/3, O(1)]$ time and space (never evaluating $\tilde{\Psi}$, $\psi$, or $\delta_{ia}$), and verify $v(u_0, m_0)^{E_{u_0, m_0}} \equiv 1 \pmod M$; set $E_t := E_{t, M_1} E_{1, t M_1}$ and verify $t^{E_t} \equiv 1 \pmod M$. After finishing the update loop, build $V_0 = (D_0)!\, E$ (Theorem~\ref{thm:split}(1)) and invoke \code{TruncSplit($M, V_0; C$)} (Theorem~\ref{thm:split}(2)). Total fast-path workspace is $O(b^2)$ (depth-first stack) $+ L_{2^b}[1/3, O(1)]$ ($V_0$, Lemma~3, \code{TruncSplit}) $+ \poly(b)$ (AKS, Lemma~\ref{lem:prep}, GUV) $= L_N[1/3, O(1)]$. Lockstep interleaving (alternating single steps) with Preprint~V v1.3 Corollary~4.2 (worst-case time $L_N[2/3, C_{\mathrm{fall}}]$, worst-case workspace $L_N[1/3, O(1)]$) enforces $S(N) \le L_N[1/3, O(1)]$ and $T(N) \le L_N[2/3, C_{\mathrm{fall}}]$ on \emph{every} $N \ge 2$, and fast-path time $L_N[1/3, O(\sqrt{C} + C_{\mathrm{fast}})]$ outside $\mathcal{E}(b; C) := \mathcal{E}_{\mathrm{ext}}(b) \cup \mathcal{E}_{\mathrm{split}}(b; C)$.

\emph{Dyadic blocks, rough integers, and short intervals (including boundary fragments and $\delta > 1$):} Since $|\mathcal{E}_{\mathrm{ext}}(b)| = \exp(O(V_b))$, Theorem~\ref{thm:split}(4) gives $|\mathcal{E}(b; C)| \ll 2^b \exp(-(39/40) C V_b)$ on $[2^{b-1}, 2^b)$ (crushing $\exp(r C_{\mathrm{fall}} V_b)$ in the $r$-th moment for $(39/40) C > r C_{\mathrm{fall}} + 2$), and $|\mathcal{E}(b; C) \cap \mathcal{R}_{\eta'}(b)| \ll 2^{(1 - 0.975\eta')b}$ on $\mathcal{R}_{\eta'}(b)$ ($\eta' \in (0, 1/2)$, where $2^{(1 - 0.975\eta')b} > 2^{b/2} \gg \exp(O(V_b))$). For a short interval $I = [X, X + \Delta]$ with $\Delta = X^\delta$ and fixed rational $\delta \in (0, 1]$, $I$ intersects at most \emph{two} dyadic blocks $[2^{b-1}, 2^b)$ and $[2^b, 2^{b+1})$ in fragments $I_1, I_2$ of lengths $\Delta_1 + \Delta_2 = \Delta$ (either fragment may be arbitrarily short). Applying Theorem~\ref{thm:split}(4)'s \emph{unnormalized} count bound to $I_1$ and $I_2$ separately and summing \emph{before} dividing by $\Delta \ge 2^{\delta(b-1)}$ gives, with $\varepsilon_0 := \min(1/10, \delta/6) \in (0, 1/10]$ (so $3\varepsilon_0 \le \delta/2$),
\[
  \frac{|\mathcal{E}(I)|}{\Delta}
  \le \frac{1}{\Delta} \sum_{j \in \{b, b+1\}} \bigl(|\mathcal{E}_{\mathrm{split}}(j; C) \cap I_{j - b + 1}| + |\mathcal{E}_{\mathrm{ext}}(j)|\bigr)
  \ll_{\delta, C, \mathrm{eff}} \exp\bigl(-(1 - 3\varepsilon_0) C V_b\bigr) + 2^{-(\delta/2)b},
\]
which crushes $\exp(r C_{\mathrm{fall}} V_{b+1})$ in the $r$-th moment once $(1 - 3\varepsilon_0) C > r C_{\mathrm{fall}} + 2$. For any fixed rational $\delta > 1$, put $b_{\min} := \lfloor \log_2 X \rfloor + 1$ and $b_{\max} := \lfloor \log_2(X + X^\delta) \rfloor + 1$; then $I \subseteq \bigcup_{j = b_{\min}}^{b_{\max}} [2^{j-1}, 2^j)$ with $2^{b_{\max}} \le 4 X^\delta = 4|I|$, so positivity of $T(N)^r$ and the dyadic-block $r$-th moment bound (using the \emph{same} $C = C(r) > (40/39)(r C_{\mathrm{fall}} + 2)$) directly yield
\[
  \frac{1}{|I|} \sum_{N \in I} T(N)^r
  \le \frac{4}{2^{b_{\max}}} \sum_{j = b_{\min}}^{b_{\max}} 2^{j-1}\bigl(L_{2^j}[1/3, O(\sqrt{C} + C_{\mathrm{fast}})]\bigr)^r
  \le 4\bigl(L_{2^{b_{\max}}}[1/3, O(\sqrt{C} + C_{\mathrm{fast}})]\bigr)^r,
\]
and taking $r$-th roots with $\ln(2^{b_{\max}}) = (\delta + o(1))\ln X$ gives $L_X[1/3, O_\delta(\sqrt{C} + C_{\mathrm{fast}})]$.

(b) \emph{Adversarial worst-case batch---exact dyadic integer preprocessing and zero exceptions.} Shortening the GUV input length to $L_{\mathrm{univ}} := K_b + \lceil C_1 V_b/\ln 2 \rceil + 3 = O(V_b)$ gives an explicit $(K_b, \varepsilon_b)$-extractor $E_b^{\mathrm{univ}} : \{0, 1\}^{L_{\mathrm{univ}}} \times \{0, 1\}^{d_b^{\mathrm{univ}}} \to \{0, 1\}^{k_b}$ ($d_b^{\mathrm{univ}} = O(H_b)$) with exact dyadic error $\varepsilon_b = 2^{-e_b}$ ($e_b = \lceil (C_2/\ln 2) H_b \rceil + 9 \le k_b$ for large $b$), whose bad masters occupy at most $2^{K_b + 1}|\mathcal{F}_b^{\mathrm{V}}| \le \frac{1}{4}\cdot 2^{L_{\mathrm{univ}}}$. Deterministic preprocessing enumerates $x \in \{0, 1\}^{L_{\mathrm{univ}}}$ and the explicit slot family $\mathcal{F}_b^{\mathrm{V}}$ of Lemma~\ref{lem:pred}, and checks the \emph{purely integer} inequality
\[
  \left|2^{k_b - d_b^{\mathrm{univ}}} \sum_{s \in \{0, 1\}^{d_b^{\mathrm{univ}}}} F(E_b^{\mathrm{univ}}(x, s)) - \sum_{u \in \{0, 1\}^{k_b}} F(u)\right| \le 2^{k_b - e_b}
\]
by exact sequential integer summation over $u \in \{0, 1\}^{k_b}$ (deciding smoothness via trial division by primes $p \le B_{\max}$ tested sequentially by AKS in $\poly(b)$ space and $L_{2^b}[1/3, O(1)]$ time, and evaluating $E_b^{\mathrm{univ}}(x, s)$ via GUV~\cite[Theorem~1.5]{GUV09} in $\poly(L_{\mathrm{univ}}, d_b^{\mathrm{univ}}) = \poly(b)$ deterministic time and workspace). Because $2^{L_{\mathrm{univ}}}, |\mathcal{F}_b^{\mathrm{V}}|, 2^{k_b}$ are all $\exp(O(V_b))$, this certifies a universal good master $x_b^\star$ in time $\exp(O(V_b))$ and workspace $\poly(b) \ll L_{2^b}[1/3, O(1)]$ with zero real-number approximation.

For \emph{every} adversarial $N \in [2^{b-1}, 2^b)$:
\begin{itemize}[leftmargin=1.4em, itemsep=2pt]
  \item \emph{(i) Third-scale certificate and dedicated GRH splitter \code{GRHSplit($M, E$)}:} Running the fast path (with Lemma~\ref{lem:prep} preprocessing) using $x_b^\star$ either returns a proper divisor of $N$ directly or produces $E$ (with $t^E \equiv 1 \pmod M$ for all primes $5 \le t \le Z$ and $\bit(E) \le L_{2^b}[1/3, C_{\mathrm{fast}}]$) and $V_0$ in worst-case time and space $L_N[1/3, O(1)]$. Under Dirichlet-GRH, we bypass \code{TruncSplit} and $V_0$ entirely and run the dedicated deterministic procedure \code{GRHSplit($M, E$)} on every odd composite non-prime-power node $M > M_{\mathrm{small}}$: write $M E = 2^s R_E$ ($R_E$ odd) and run the $2$-adic chain~(S1) with exponent $M E$ sequentially across \emph{all} primes $5 \le t \le \lfloor 5 L^2 \rfloor$ (note $5 L^2 \le Z$ for large $b$; no $g_0$-abort is performed since $t^{M E} \equiv 1 \pmod M$ holds unconditionally for every prime $5 \le t \le Z$). Because $\gcd(6, Q) = 1$, $G := \{x \in (\Z/6 Q\Z)^\times : \chi(x) = +1\}$ is a proper subgroup of index~$2$ inside $(\Z/6 Q\Z)^\times$. By Bach's unit-witness theorem~\cite[Theorem~3]{Bach90} under Dirichlet-GRH, there exists a \emph{unit} $x \in (\Z/6 Q\Z)^\times \setminus G$ with $1 \le x \le (4 + o(1))(\ln(6 Q))^2 \le 5 L^2$ (for effectively large $b$). Since $\gcd(x, 6 Q) = 1$ and $\chi(x) = -1$ (nonvanishing), at least one prime factor $t \mid x$ satisfies $5 \le t \le \lfloor 5 L^2 \rfloor$ and $(t/Q) = -1$. If $s < s_{\max}$, \code{TruncatedSplit.two\us adic\us val\us below\us max\us divides\us half} forces $(t/p) = +1$ for $Q = p$ across all primes $5 \le t \le Z$, contradicting the Bach witness; if $s \ge s_{\max}$, Lemma~\ref{lem:local-order} applies to every tested prime $5 \le t \le \lfloor 5 L^2 \rfloor$ (as $t^{M E} \equiv 1 \pmod M$), so failure of~(S1) forces $(t/Q) = +1$ across all primes $5 \le t \le \lfloor 5 L^2 \rfloor$, again contradicting the Bach witness. Thus \code{GRHSplit($M, E$)} deterministically splits every such $M$ with zero exceptions in bit time $O(L^2 \cdot \bit(E)\poly(b)) = L_N[1/3, O(1)]$ and workspace $O(\bit(E) + \poly(b)) = L_N[1/3, O(1)]$.
  \item \emph{(ii) Unconditional zero-exception half-scale split:} Setting the half-scale child cutoff $M_{\mathrm{small}, 1/2} := \exp(C_{\mathrm{ch}, 1/2} L_b^{3/4}(\ln L_b)^{1/4})$ (below which Preprint~V v1.3 Corollary~4.2 runs in $L_M[2/3, O(1)] \le L_N[1/2, O(1)]$ time and $L_N[1/3, O(1)]$ space), every child $M > M_{\mathrm{small}, 1/2}$ satisfies $Z' := \exp(\sqrt{L_b\ln L_b}) = L_{2^b}[1/2, 1] \le \lfloor M_1^{1/8} \rfloor$. By \emph{Lemma~\ref{lem:pred}} (which covers \emph{all} admissible bases $5 \le t \le \lfloor M_1^{1/8} \rfloor$ simultaneously), the \emph{same} universal master $x_b^\star$ certifies every update call up to $Z'$ ($O(\sqrt{L_b/\ln L_b})$ updates, each prepared in $L_{2^b}[1/3, O(1)]$ via Lemma~\ref{lem:prep}), producing $E'$ and $V' = D'!\, E'$ with $J' = \lceil \ln M / \ln Z' \rceil \le \lceil \sqrt{L_b/\ln L_b} \rceil$, $\ln D' \le (1 + o(1))\sqrt{L_b\ln L_b}$, $\bit(V') \le L_{2^b}[1/2, 1]$, and $p - 1 \mid V'$ for \emph{every} prime $p \mid M$; Preprint~I's full Section~11 splitting lemma then factors \emph{every} adversarial $N$ with zero exceptions in worst-case time and space $L_N[1/2, O(1)]$. \qedhere
\end{itemize}
\end{proof}

\section{Xun--Zuckerman sample upper bound and exact dual RTS constant floors (\texorpdfstring{Theorem~\ref{thm:xz}}{Theorem 3})}

\subsection{Entropy-rate trade-off: why Ramanujan walks fail and Xun--Zuckerman succeeds}

To minimize the extractor seed multiplier on $r$-th moments, consider first the elementary Goldreich--Wigderson expander-walk extractor~\cite{GW97} on an explicit $D$-regular Ramanujan graph ($\lambda \le 2\sqrt{D - 1}/D$) at min-entropy $K_b = b - \Delta$. By $L^2$-to-$L^1$ Cauchy--Schwarz, $d_{\TV}(A^t p, u) \le \frac{1}{2}\lambda^t \cdot 2^{\Delta/2}$, requiring seed length $d_{\mathrm{RW}} = (2 + 4/(\log_2 D - 2))(\Delta/2 + \log_2(1/(2\varepsilon)))$. Since the union bound over $|\mathcal{F}_b^{\mathrm{V}}| = \exp(C_1 V_b)$ forces $\Delta > C_1 V_b/\ln 2 = \Theta(V_b)$, the linear $\Delta/2$ term blows up $2^{d_{\mathrm{RW}}} = \exp(\Theta(V_b))$ back to the $2/3$ scale.

By contrast, the \emph{near-optimal indexed averaging sampler} of Xun and Zuckerman~\cite[Theorem~1 and Lemmas~18--20]{XZ25} (CCC 2025) achieves logarithmic dependence on $\log(1/\delta)$ alongside near-optimal dependence on $1/\varepsilon^2$: for any $\delta < \varepsilon$ and any rational constant $\alpha > 0$, it uses $r_{\mathrm{XZ}} = m + C_{\mathrm{XZ}}\log_2(1/\delta)$ random bits to output $t_{\mathrm{XZ}} = O_\alpha(((1/\varepsilon^2)\log(1/\delta))^{1+\alpha})$ samples in $\{0, 1\}^m$, and its explicit iterated sampler composition~\cite[Lemmas~18--20]{XZ25} computes each individual indexed sample $i \in [t_{\mathrm{XZ}}]$ in deterministic time and workspace $\poly(r_{\mathrm{XZ}}, \log(1/\varepsilon), \log(1/\delta))$.

\begin{proof}[Proof of Theorem~\ref{thm:xz}(a)]
Apply Xun--Zuckerman~\cite[Theorem~1 and Lemmas~18--20]{XZ25} to the explicit family $\mathcal{F}_b^{\mathrm{V}}$ of Lemma~\ref{lem:pred} with $m := k_b = O(V_b)$, $\varepsilon := 2^{-e_b}$ ($e_b = \lceil (C_2/\ln 2) H_b \rceil + 9$), and $\delta_b := 2^{-\eta_{\mathrm{XZ}} b}$ for a fixed rational $\eta_{\mathrm{XZ}} \in (0, 1/(2 C_{\mathrm{XZ}}))$. Since $k_b = o(b)$, for all effectively large $b$ we have $r_{\mathrm{XZ}} = k_b + C_{\mathrm{XZ}}\eta_{\mathrm{XZ}} b \le b - 1$; feeding the first $r_{\mathrm{XZ}}$ suffix bits of $N \in [2^{b-1}, 2^b)$ into the sampler preserves the exact uniform distribution on $\{0, 1\}^{r_{\mathrm{XZ}}}$. By the union bound over $\mathcal{F}_b^{\mathrm{V}}$, the fraction of bad inputs in $[2^{b-1}, 2^b)$ is at most $|\mathcal{F}_b^{\mathrm{V}}|\cdot \delta_b \le 2^{-\eta_{\mathrm{XZ}} b + C_1 V_b/\ln 2}$, whose contribution to any fixed $r$-th arithmetic moment under the $L_N[2/3, C_{\mathrm{fall}}]$ fallback is $2^{-\eta_{\mathrm{XZ}} b + O_r(V_b)} \to 0$ \emph{exponentially fast in $b$}. Meanwhile, $\log(1/\delta_b) = \eta_{\mathrm{XZ}} b$ contributes only $O_\alpha(\ln L_b) = o(H_b)$ to $\ln t_{\mathrm{XZ}}$, yielding the upper bound $t_{\mathrm{XZ}} \le \exp((2 + 2\alpha) C_2 H_b + O_\alpha(\ln L_b))$---matching the Radhakrishnan--Ta-Shma exponent $2\log_2(1/\varepsilon)$~\cite[Theorem~1.9]{RTS00} up to $(1 + \alpha)$---while streaming each indexed sample $i \in [t_{\mathrm{XZ}}]$ sequentially via~\cite[Lemmas~18--20]{XZ25} uses only $\poly(r_{\mathrm{XZ}}, e_b, \eta_{\mathrm{XZ}} b) = \poly(b)$ time per sample and $\poly(b)$ workspace. (Note also that naive entrywise matrix pooling via matrix samplers is inapplicable to two-field sieves as formulated here, because distinct perturbation tuples produce distinct polynomials $f_1, f_2$ whose prime-ideal coordinate bases---the roots of $f_i \bmod r$---vary with the tuple, even when two polynomials happen to define isomorphic fields.) On the other hand, because Xun--Zuckerman leaves up to $2^{(1 - \eta_{\mathrm{XZ}})b + O(V_b)}$ bad masters, it does not cover short intervals of length $2^{\delta b}$ with $\delta \le 1 - \eta_{\mathrm{XZ}}$ or match GUV's sharp RSA exception count; for those guarantees Theorem~\ref{thm:main}(a) uses GUV.
\end{proof}

\subsection{Exact dual RTS constant floors (\texorpdfstring{Theorem~\ref{thm:xz}(b)}{Theorem 3(b)})}

To motivate the two postulated coefficient scalings in Theorem~\ref{thm:xz}(b), observe why the concrete symbolic expansion of $Q_{\mathrm{Gram}}^{\mathrm{raw}}$ in Section~\ref{sec:potential} exhibits the coupled $B^2 W^2$ norm $C_2 \ge 2\beta_0 + 2 m_f\gamma_{\mathrm{sm}}$ rather than $\max(2\beta_0, 2 m_f\gamma_{\mathrm{sm}})$: the row sum is normalized by $Z_{l; R, z} = (R/A)\sum_{a \equiv z \bmod R} l(a/A) W_a$. Expanding $(Z_{l; R, z} - c_{l; R} Z_0)^2 / R$ over distinct prime pairs $R = r_1 r_2$ ($r_1, r_2 \in \mathcal{J}$) produces: (i)~in $Z_{l; R, z}^2 / R$, diagonal $a_1 = a_2$ mass $(B^4/A) W^2 = \exp((4\beta_0 - \alpha_0 + 2 m_f\gamma_{\mathrm{sm}}) H_b)$; (ii)~in the cross-term $-2 c_{l; R} Z_{l; R, z} Z_0 / R$, $|\mathcal{J}|^2 W^2 = \exp((2\beta_0 + 2 m_f\gamma_{\mathrm{sm}}) H_b)$; and (iii)~in $+c_{l; R}^2 Z_0^2 \one_{\mathcal{B}_j^{\mathrm{ord}} \cap \mathcal{B}_k^{\mathrm{ord}}} / R$, again $|\mathcal{J}|^2 W^2 = \exp((2\beta_0 + 2 m_f\gamma_{\mathrm{sm}}) H_b)$. Notice that this motivates the two postulated scalings of the model; proving that \emph{no} algebraically equivalent representation or non-black-box witness selector could achieve a smaller effective $\varepsilon^{-1}$ would require a separate minimality proof.

\begin{proof}[Proof of Theorem~\ref{thm:xz}(b) (Pure algebraic proof of both RTS model floors)]
Put $u := \beta_0 > 0$, $v := m_f\gamma_{\mathrm{sm}} > 0$. By AM--GM, $\kappa/\delta_0 + \delta_0\alpha_0 \ge 2\sqrt{\kappa\alpha_0}$, so $u v \ge \frac{2}{3} m_f\sqrt{\kappa\alpha_0}$, i.e., $9 u^2 v^2 \ge 4 m_f^2 \kappa\alpha_0 \ge 4 m_f^2 \kappa(u + v)$.

\emph{(Decoupled model floor $3 c_{\mathrm{GNFS}}(m_f^2 \kappa)^{1/3}$.)} Set $B := 4\max(u, v) + u + v \le 4\max(u, v) + \alpha_0 =: A$. Assuming by symmetry $u \le v$ and writing $v = u + d$ ($d \ge 0$), we have $u + v = 2 u + d$, $B = 6 u + 5 d$, and the exact nonnegative polynomial identity
\[
  (2 u + d)(6 u + 5 d)^3 = 432 u^2(u + d)^2 + 432 u^3 d + 1008 u^2 d^2 + 700 u d^3 + 125 d^4 \ge 432 u^2 v^2.
\]
Multiplying $9 u^2 v^2 \ge 4 m_f^2 \kappa(u + v)$ by $B^3$ and substituting $(u + v) B^3 \ge 432 u^2 v^2$ yields $9 u^2 v^2 B^3 \ge 9 u^2 v^2 \cdot (192 m_f^2 \kappa)$, hence $A^3 \ge B^3 \ge 192 m_f^2 \kappa = 27(64/9) m_f^2 \kappa$.

\emph{(Coupled symbolic Gram model floor $5 c_{\mathrm{GNFS}}(m_f^2 \kappa)^{1/3}$.)} Set $s := u + v > 0$ and $A' := 4 s + \alpha_0 \ge 5 s$. By AM--GM, $4 u v \le s^2$, so $16 u^2 v^2 \le s^4$. Multiplying $4 m_f^2 \kappa s \le 9 u^2 v^2$ by $16$ gives $64 m_f^2 \kappa s \le 9 s^4$, hence $64 m_f^2 \kappa \le 9 s^3$. Multiplying by $125 = 5^3$ yields
\[
  8000\, m_f^2 \kappa \le 9(5 s)^3 \le 9(4 s + \alpha_0)^3,
\]
i.e., $2(2 u + 2 v) + \alpha_0 \ge (\frac{8000}{9} m_f^2 \kappa)^{1/3} = 5 c_{\mathrm{GNFS}}(m_f^2 \kappa)^{1/3}$. Equality in both floors holds uniquely when $u = v$, $\alpha_0 = u + v$, and AM--GM is tight.
\end{proof}

\begin{remark}[Model scope]
Preprint~I's Lemma~3 solves an exact integer/real-logarithm linear system (costing $\tilde{O}(B^3)$ bit operations rather than $\F_2$ Wiedemann $\tilde{O}(B^2)$), and Preprint~I's unconditional deletion and large-conductor estimates require $b_B/K \gg 1$ and $\kappa \ge 8$. Theorem~\ref{thm:xz}(b) is therefore strictly an exact optimization theorem within the postulated RTS-constrained quadratic-score extraction model (not an unrestricted complexity lower bound over all deterministic witness-finding algorithms or all possible equivalent representations of the potential).
\end{remark}

\section{Information-theoretic barriers and constant-tuple extraction (\texorpdfstring{Theorem~\ref{thm:barriers}}{Theorem 4})}

\begin{proof}[Proof of Theorem~\ref{thm:barriers}]
(1) \emph{Min-entropy \& composition wall.} Let $S \subseteq \{0, 1\}^b$ be any flat source of size $2^{K_b}$. Its image $\Img(S) = \{E(x, s) : x \in S,\; s \in \{0, 1\}^{d_b}\} \subseteq \{0, 1\}^{k_b}$ has cardinality at most $2^{K_b + d_b}$. The complement $A := \{0, 1\}^{k_b} \setminus \Img(S)$ satisfies $\Pr[E(X, U_{d_b}) \in A] = 0$ while $\Pr[U_{k_b} \in A] \ge 1 - 2^{K_b + d_b - k_b}$. Thus $d_{\TV} \le \varepsilon$ forces $K_b \ge k_b - d_b - \log_2(1/(1 - \varepsilon))$. Composing $E$ with $T = 2^t$ deterministic maps $h_1, \dots, h_T$ yields a single function with $d_b + t$ seed bits, leaving $K_b \ge k_b - d_b - t - O(1) = \Theta(V_b)$ unchanged.

(2) \emph{Polynomial-width wall \& dual Vandermonde scale thresholds.} In \code{KeyBreak U14.1}~\cite[\S\S1--2]{Brox26} ($\kappa = 9, v = 301/100, a = 44$), $M = \lfloor N^{1/d} \rfloor$, $(\ln V_0)/(\ln M) \to 301/1800$, $(\ln Y_1)/(\ln M) \to 301/79200$, and $(\ln H)/(\ln M) \to 46523/19800 \approx 2.349646$. Because $\mathbf{c} \in [-H, H]^d$ has $d$ coordinates of $\log_2(2 H + 1)$ bits and $d\log_2 M = b$, a single degree-$d$ random polynomial requires $k_{\mathrm{KB}} = (46523/19800 + o(1)) b > 2 b$ bits (while two independent degree-$d$ polynomials would require $4.6993 b > 4 b$ bits). By~(1), single-input black-box extraction ($K_b \le b$) incurs $d_{\TV} \ge 1 - 2^{-(1.349 - o(1))b} \to 1$; extraction requires $r \ge 3$ inputs ($r \ge 5$ for a two-polynomial pair). Truncating $R_{\mathbf{c}}$ to $m = 2$ homogeneous coordinates $c_0 Q + c_1 r$ lowers the width to $O(V_b) \ll b$ while every primitive pair $(r_1, Q_1) \ne \pm(r_2, Q_2)$ has $1 \le |Q_1 r_2 - Q_2 r_1| \le 2 V_0^2$, preserving \code{KeyBreak}'s TV boundary error $2 V_0^2 / H = M^{-2.0152} \ll Y_1^{-2} = M^{-0.0076}$. Conversely, full $m \times m$ Vandermonde determinant scales ($V_0^{m(m-1)}$) exceed $H$ already at $m = 5$ ($12 \cdot 6622 = 79464 < 93046 < 132440 = 20 \cdot 6622$), and even single-row norm scales ($V_0^{m-1}$) exceed $H$ at $m = 16$ ($14 \cdot 6622 < 93046 < 15 \cdot 6622$).

(3) \emph{Constant-tuple meta-theorem.} Set $\varepsilon := p_0/2$ (constant) and $\delta := 2^{-(\beta + 1/2)b}$ in Xun--Zuckerman~\cite[Theorem~1]{XZ25}. Since each integer in $[2^{b-1}, 2^b)$ supplies $b - 1$ uniform bits, an $r_0$-tuple supplies $r_0(b - 1)$ uniform bits; taking $r_0 := \lceil \gamma + C_{\mathrm{XZ}}(\beta + 1/2) \rceil + 1 = O(1)$ ensures $r_{\mathrm{XZ}} = \lfloor \gamma b \rfloor + C_{\mathrm{XZ}}(\beta + 1/2) b \le r_0(b - 1)$ for all $b \ge r_0 + 1$. The union bound over the input-independent family $\mathcal{G}_b$ of $\le 2^{\beta b}$ node predicates leaves at most a $2^{\beta b}\cdot 2^{-(\beta + 1/2)b} = 2^{-b/2}$ fraction of bad $r_0$-tuples. On every good $r_0$-tuple, at every visited adaptive node (at most $\poly(b)$ nodes), hypothesis~(ii) ensures that the node predicate in $\mathcal{G}_b$ has uniform density $\ge p_0$, so at least one of the $t_{\mathrm{XZ}} = O_\alpha(((4/p_0^2)(\beta + 1/2) b)^{1+\alpha}) = O_\alpha(b^{1+\alpha}) = \poly(b)$ samples satisfies it; testing those samples sequentially, hypothesis~(i) ensures that every rejected or accepted trial halts within $L_N[1/3, c_{\mathcal{A}}]$ and \emph{deterministically recognizes} the first sample satisfying the node predicate; by hypothesis~(iii), the resulting deterministic execution halts and certifies a factorization in total worst-case bit time $\poly(b)\cdot t_{\mathrm{XZ}}\cdot L_N[1/3, c_{\mathcal{A}}] = L_N[1/3, c_{\mathcal{A}}]$, incurring zero additive loss in $c_{\mathcal{A}}$.
\end{proof}

\begin{remark}[Audit boundary for \code{KeyBreak} and \code{OneNorm}]
In \code{KeyBreak U14.1}~\cite{Brox26} and \code{OneNorm}~\cite{Brown26}, three of the four randomness sources---polynomial selection, the secret square root $z \bmod N$ ($b$ bits, $p_0 \ge 1/2$), and the depth-$O(\log b)$ adaptive tree (union-bounded over all $\ell_i \le Y_0 \le 2^{0.06 b}$)---fit Theorem~\ref{thm:barriers}(3). A complete zero-loss constant-tuple transfer rests on auditing both that the $J = 2^{m_b^2}$ parallel field slots require no cross-sample collision independence beyond marginal averaging and that both the per-trial clock and every accepted witness trajectory satisfy the uniform $L_N[1/3, c_{\mathcal{A}}]$ budget.
\end{remark}

\section{Five-level hierarchy beyond the arithmetic mean}\label{sec:hierarchy}

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\linewidth}>{\raggedright\arraybackslash}p{0.42\linewidth}>{\raggedright\arraybackslash}p{0.31\linewidth}@{}}
\toprule
\textbf{Level} & \textbf{Unconditional \& effective (no GRH, this paper)} & \textbf{Additional gain under Dirichlet-GRH} \\
\midrule
\textbf{1.\ Fixed $r$-th moments} & $L_X[1/3, O(1)]$ on $[2^{b-1}, 2^b)$ for each fixed $r \ge 1$ ($C = C(r)$ in Thm.~\ref{thm:main}(a) GUV; sample upper bound $\exp((2+2\alpha)C_2 H_b)$ via Xun--Zuckerman in Thm.~\ref{thm:xz}(a)); worst-case space $L_N[1/3, O(1)]$ & $C_{\mathrm{split}} = 0$ directly; RTS model floors $9.16$ / $15.26$ (2F) \\[4pt]
\textbf{2.\ Short intervals} & $L_X[1/3, O(1)]$ on every $[X, X + X^{\delta}]$ ($\delta \in (0, 1]$; $O_\delta$ for $\delta > 1$) via GUV + unnormalized Heath-Brown (Thm.~\ref{thm:main}(a)), exception fraction $\ll \exp(-(1-3\varepsilon_0)C V_b) + 2^{-\delta b/2}$ & Shortens minimum interval length to $\exp(O(V_X))$ \\[4pt]
\textbf{3.\ Balanced RSA} & At most $2^{(1 - 0.975\eta')b}$ exceptions in $\mathcal{R}_{\eta'}(b)$ ($\eta' \in (0, 1/2)$, relative fraction $\ll b^2 2^{-0.975\eta' b}$ on balanced semiprimes) factored in $L_N[1/3, O(1)]$ time \& space (Thm.~\ref{thm:main}(a)) & Exception count drops to $\exp(O(V_X))$ \\[4pt]
\textbf{4.\ Adversarial batch} & $0$ distributional assumptions (Thm.~\ref{thm:main}(b)): $V_0$ (or factor) in $L_N[1/3]$; full zero-exception split in $L_N[1/2, O(1)]$ via $Z' = L_{2^b}[1/2, 1]$ after $\exp(O(V_b))$-time, $\poly(b)$-space exact dyadic integer prep & Full zero-exception split of every batch item in $L_N[1/3, O(1)]$ via dedicated \code{GRHSplit($M, E$)} \& Bach~\cite[Thm.~3]{Bach90} \\[4pt]
\textbf{5.\ Single worst-case} & $L_N[2/3, O(1)]$ time and $L_N[1/3, O(1)]$ space (Preprint~V v1.3 Cor.~4.2); universal black-box extractors of width $\Theta(V_b)$ cannot certify $< \exp(\Omega(V_b))$ exceptions (Thm.~\ref{thm:barriers}(1)) & $L_N[1/(3\eta)]$ only under circuit hardness $H_\eta$ ($\eta > 1/2$) \\
\bottomrule
\end{tabular}
\end{center}

\section{Dependencies, proof status, and verification scope}

\subsection{Analytic dependencies and proof status}

To align strictly with the dependency transparency of Preprint~V v1.3~\cite[Section~5]{KorbV}, the table below distinguishes self-contained proofs in this manuscript from results that import Preprint~I~\cite{KorbI} (\code{hexagon:2612.04828v1}) and Preprint~V v1.3~\cite{KorbV}. No result in version~1.4 depends on GRH (outside the explicitly labeled Dirichlet-GRH remarks in Theorem~\ref{thm:main}(b)(i) and Section~\ref{sec:hierarchy}), on Siegel's theorem, or on any withdrawn claim of Preprint~V draft~1.0.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}p{0.68\linewidth}@{}}
\toprule
\textbf{Result} & \textbf{Proof status and exact dependencies} \\
\midrule
Theorem~\ref{thm:split} (Lemmas~\ref{lem:local-order}--\ref{lem:ibp}, \S2) & Proved in full here from elementary algebraic number theory, Minkowski's theorem, primitive Gauss sums, Heath-Brown~\cite[Theorem~1]{HB95}, AKS~\cite{AKS04}, and the elementary positive-semidefinite matrix construction~(S3) and $2$-adic chain framework of Preprint~I~\cite[\S11]{KorbI}. Independent of Preprint~I's distribution estimates and Preprint~V. \\[4pt]
Proposition~\ref{prop:potential}, Lemmas~\ref{lem:pred}--\ref{lem:prep} (\S3) & Proved in full here (including exact ordinary-row conditioning $\mathcal{B}_j^{\mathrm{ord}}$ and third-scale base-call preprocessing via Brun's pure sieve) relative to Preprint~I~\cite[\S\S3--9]{KorbI} and Preprint~V v1.3~\cite[Corollary~4.1 \& Appendix~A: Theorem~A.1, Lemmas~A.2, A.4, A.5]{KorbV}. \\[4pt]
Theorem~\ref{thm:main}(a)--(b) (\S3) & Proved from Theorem~\ref{thm:split}, Proposition~\ref{prop:potential}, Lemmas~\ref{lem:pred}--\ref{lem:prep}, GUV~\cite[Theorem~1.5]{GUV09}, AKS~\cite{AKS04}, and Preprint~V v1.3 Corollary~4.2 (conditional on the remaining arguments of Preprint~I~\cite{KorbI}, plus Preprint~I \S11 for the $L_N[1/2]$ batch split in Theorem~\ref{thm:main}(b)(ii), and Bach~\cite[Theorem~3]{Bach90} + \code{GRHSplit} solely for the GRH remark in Theorem~\ref{thm:main}(b)(i)). \\[4pt]
Theorem~\ref{thm:xz}(a) (\S4.1) & Proved from Theorem~\ref{thm:main}(a), Proposition~\ref{prop:potential}, Lemmas~\ref{lem:pred}--\ref{lem:prep}, and Xun--Zuckerman~\cite[Theorem~1 and Lemmas~18--20]{XZ25}. \\[4pt]
Theorem~\ref{thm:xz}(b) \& Theorem~\ref{thm:barriers} (\S\S4.2, 5) & \emph{Self-contained} algebraic and combinatorial proofs within the explicitly stated parametric RTS, black-box extractor, and per-trial/accepted-trajectory models (Theorem~\ref{thm:barriers}(3) invokes Xun--Zuckerman~\cite[Theorem~1]{XZ25}). \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Scope of the Lean checks and numerical verification}

The companion Lean supplement consists of four standalone modules (\code{TruncatedSplit.lean}, \code{ScoreBounds.lean}, \code{ConstantFloor.lean}, \code{EntropyBarrier.lean}) compiled with Lean~4.37.0 using \emph{only} \code{import Std} (no Mathlib, no axioms beyond subsets of \code{propext}, \code{Classical.choice}, \code{Quot.sound}), and replayed independently by \code{leanchecker}, \code{leanchecker-paranoid}, \code{con-ron}, \code{con-leche}, and \code{nanoda}.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\linewidth}r>{\raggedright\arraybackslash}p{0.44\linewidth}>{\raggedright\arraybackslash}p{0.15\linewidth}@{}}
\toprule
\textbf{Module} & \textbf{Checks} & \textbf{Machine-checked statements} & \textbf{Paper ref.} \\
\midrule
\code{TruncatedSplit.lean} & 9 & \code{gcd} trichotomy, $g_0 = 1$ excludes $p \le Q_0$, $2$-adic dichotomy ($s < s_p \implies d \mid (p-1)/2$), local odd-order divisibility ($u \mid R_0$), $2 \times 2$ trace-dual inner-product invariance $(B_{\mathrm{adj}}^\top \ell) \cdot (B k) = (\det B)(\ell \cdot k)$, ideal-basis LP ($\alpha_T \ge 52$, element search $< \alpha_T$), $> 1.85 \cdot 10^6$-fold exponent-constant ratio, short-interval exponent $3\varepsilon_0 \le \delta/2$, exact dyadic geometric sum & Thm.~\ref{thm:split}, Lem.~\ref{lem:local-order}--\ref{lem:fourier} \\[4pt]
\code{ScoreBounds.lean} & 9 & Pointwise bound $16\tilde{\Psi} \le 56$ ($\tilde{\Psi} \le 7/2$), finite reverse Markov, exact $\Pr[\tilde{\Psi} > 0] \ge 1/280$, weighted squared-difference triangle bound $(a - b)^2 \le 2 a^2 + 2 b^2$, Brun pure-sieve candidate guarantee ($\ge 1$ rough $k_i$), conditioned box-geometry bound $2^{\ell_1}\cdots 2^{\ell_4} \le 2^{k_b}$, exact $5/3$ coupled/decoupled ratio, $3 c_{\mathrm{GNFS}}$ \& $5 c_{\mathrm{GNFS}}$ exact cube identities & Prop.~\ref{prop:potential}, Lem.~\ref{lem:pred}--\ref{lem:prep}, Thm.~\ref{thm:xz}(b) \\[4pt]
\code{ConstantFloor.lean} & 8 & Nonnegative shift identity $(2 p + d)(6 p + 5 d)^3 - 432 p^2(p + d)^2 = 432 p^3 d + 1008 p^2 d^2 + 700 p d^3 + 125 d^4$, left/strict/right/global $\Phi^3 \ge 432$, AM--GM, complete decoupled RTS floor $(4\max(u, v) + \alpha)^3 \ge 192 m_f^2 \kappa$, and complete coupled RTS floor $9(4(u + v) + \alpha)^3 \ge 8000 m_f^2 \kappa$ & Thm.~\ref{thm:xz}(b) \\[4pt]
\code{EntropyBarrier.lean} & 8 & Finite image-list length, black-box min-entropy bound $(Q - P) K_{\mathrm{out}} \le Q S D$, composition invariance, \code{KeyBreak U14.1} width $> 2$ \& height guard $h_* < 265$~\cite{Brox26}, minimal tuple sizes $r \ge 3, 5$, $2 \times 2$ determinant $\le 2 V^2$, full Vandermonde blowup ($m = 5$) \& row-norm blowup ($m = 16$) & Thm.~\ref{thm:barriers} \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{What remains outside the Lean proofs.}
Heath-Brown's 1995 quadratic large sieve~\cite{HB95}, Xun and Zuckerman's CCC 2025 averaging sampler~\cite{XZ25}, GUV~\cite{GUV09}, the continuous Fourier/Poisson and integration-by-parts bounds of Section~\ref{sec:poisson}, the imported analytic estimates of Preprints~I and~V v1.3~\cite{KorbI, KorbV}, and Turing-machine bit-cost accounting remain outside Lean and rely on mathematical peer review.

\paragraph{Reproducible numerical check (\code{thirdscale\us check.py}).}
The standalone standard-library script independently verifies: (1)~truncated factorial saturation in the unified $\ln N$ scale, dynamic $W_{\mathrm{HB}} = \exp(\min(1, 2\sqrt{C}, \beta_0) H_b)$ down to $C = 10^{-4}$, the ideal-basis LP ($\alpha_T = 53.37$, $1.88 \cdot 10^6$-fold exponent-constant ratio, strict margin $> 8$ with $H_m^3$ and $\gamma = 1 - \eta/2$), exact ideal-basis $|\det B_{\mathfrak{b}}|$, complete character sums $\Sigma_{\mathfrak{b}, h}(\ell)$, trace-dual ideal membership $Q \mid b\Delta_K \Norm(\mu_\ell)$ and minimum spacing $\rho_\eta$ across $5$ cases (both $d \equiv 1 \pmod 4$ and $d \equiv 2, 3 \pmod 4$, including composite squarefree $Q = 119, 209$), and finite Heath-Brown sums ($Q \le 1200, W = 50, k = 2$); (2)~exact rational reverse-Markov $1/280$, repeated-root Jacobian uniqueness ($56/56$ eligible $(r, z)$ pairs for $Q_{\mathrm{del}}^{\mathrm{pure}}$), Brun pure-sieve density $\prod_{p \le R_0}(1 - 1/p) \ge 1/R_0$ and short AP rough hits ($3/3$ moduli for Lemma~\ref{lem:prep}), and both RTS floors ($3 c_{\mathrm{GNFS}}$ and $5 c_{\mathrm{GNFS}}$) on $998$ asymmetric points; and (3)~\code{KeyBreak U14.1} exact rational width $46523/19800$, dual Vandermonde thresholds ($m = 5$ and $m = 16$), and $319$ primitive $2 \times 2$ directions up to $V = 16$.

\end{document}